\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem,microtype,tikz}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\setlist{itemsep=2pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\F}{\mathcal F}
\title{Additive Integrality Gaps and Approximation Hardness\\for Bin Packing with Three Items per Bin}
\author{Klaus Jansen \and Felix Ohnesorge \and Lis Pirotton}
\date{18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(n\) denote the number of explicitly listed items in a bin packing instance, and write \(\F(n)=\sqrt{\log n/\log\log n}\).
We construct instances with distinct rational item sizes arbitrarily close to \(1/3\), total size and configuration LP optimum both equal to \(n/3\), and additive integrality gap at least \((1/2-o(1))\F(n)\).
The construction applies to every sufficiently large \(n\). We also obtain the second-order lower bound $x/4-(1/8+o(1))x/\log x$, where $2\log n=x^2(\log x+\log\log x)$.
For each fixed \(0<\gamma<1/174\), we prove that it is NP-hard to distinguish instances with optimum \(n/3\) from instances with optimum greater than \(n/3+\gamma\F(n)\), even under the same size, volume and fractional-optimum restrictions. If all sizes must be distinct, the hardness result holds for every fixed \(0<\gamma<1/2625\).
The common geometric ingredient is an ordered tree of nested intervals. Sharing a list of durations among multiple trees improves the integrality-gap constant. In the reduction from 3-SAT, two trees corresponding to opposite literals share both a list of durations and two limited supplies of items. A construction of full fractional packings, independent of the satisfiability of the formula, ensures the exact-volume condition.
\end{abstract}

\section{Introduction}

In bin packing, we are given \(n\) items of rational sizes \(a_1,\ldots,a_n\in(0,1]\). A bin has capacity one, and an item must be placed in exactly one bin. The objective is to minimize the number of bins. We denote the optimum by \(\OPT(I)\), where \(I\) is the instance. The input lists every physical item separately, even if several items have the same size. The sizes are encoded in binary. Polynomial running time means polynomial in this binary input length.

A configuration is a collection of items fitting into one bin. We consider two versions of the configuration linear programming relaxation. In the version using physical items (the subset formulation), let \(\mathcal C\) be the set of subsets \(C\subseteq\{1,\ldots,n\}\) with \(\sum_{i\in C} a_i\le1\). For each configuration \(C\), a variable \(x_C\ge0\) specifies its fractional multiplicity. The relaxation is
\[
 \min\left\{\sum_{C\in\mathcal C}x_C:\ 
 \sum_{C\ni i}x_C\ge1\quad(1\le i\le n),\quad x_C\ge0\right\}.
\]
In the size-type formulation, a configuration is a multiset of numerical sizes of total size at most one; it may repeat a size more often than its multiplicity in the input. The constraint for a size of multiplicity \(m\) requires at least \(m\) copies in the weighted configurations. Both relaxations lower-bound \(\OPT(I)\), and both have value at least the total volume \(\sum_i a_i\): multiply each demand constraint by its size, sum the constraints, and use that each configuration has load at most one. A fractional packing is called \emph{full} if it uses only configurations of load exactly one and covers each item with weight exactly one. Such a packing with physical-item subsets has value \(\sum_i a_i\) and also gives a solution of the size-type relaxation by aggregating equal sizes. Consequently, both LP values are equal to the total volume whenever a full fractional packing of physical items exists. In this case we write \(\LP(I)\) for their common value.

We study the additive integrality gap \(\OPT(I)-\LP(I)\) and the hardness of approximating \(\OPT(I)\) within an additive error. All logarithms are natural. For sufficiently large \(n\), define \(\F(n)=\sqrt{\log n/\log\log n}\).

\begin{theorem}[Additive integrality gap]\label{thm:gap}
For every fixed \(\varepsilon>0\) and every sufficiently large integer \(n\), there exists a bin packing instance \(I\) of \(n\) distinct rational sizes in \((1/3-\varepsilon,1/3+\varepsilon)\cap(1/4,1/2)\) such that
\[
 \sum_{i=1}^n a_i=\LP(I)=n/3,
 \qquad \OPT(I)-\LP(I)\ge (1/2-o(1))\F(n).
\]
More precisely, if \(x=x(n)>e\) is the unique solution, for sufficiently large \(n\), of \(2\log n=x^2(\log x+\log\log x)\), the lower bound is
\[
 \OPT(I)-\LP(I)\ge \frac{x}{4}-\left(\frac18+o(1)\right)\frac{x}{\log x}.
\]
The sizes have polynomial total binary encoding length in \(n\).
\end{theorem}

\begin{theorem}[Additive approximation hardness]\label{thm:hard}
Fix \(\varepsilon>0\) and \(0<\gamma<1/174\). It is NP-hard, by a polynomial-time reduction from 3-SAT, to distinguish the following two cases for instances of \(n\) rational items in \((1/3-\varepsilon,1/3+\varepsilon)\cap(1/4,1/2)\), with \(n\) divisible by three and \(\sum_i a_i=\LP(I)=n/3\):
\[
 \text{YES: }\OPT(I)=n/3,
 \qquad \text{NO: }\OPT(I)>n/3+\gamma\F(n).
\]
If the items are additionally required to have distinct sizes, the same statement holds for every fixed \(0<\gamma<1/2625\).
\end{theorem}

In particular, unless \(\mathrm P=\mathrm{NP}\), there is no polynomial-time algorithm with an additive guarantee of \(o(\F(n))\) on either class. On our hardness instances \(\LP(I)=n/3\), so the asymptotic scale can equivalently be expressed in terms of \(\LP(I)\). Since \(n/3\le\OPT(I)\le n\), it can also be expressed, up to a factor tending to one, in terms of \(\OPT(I)\).

\paragraph{The configuration relaxation and the integer round-up conjectures.}
The size-type relaxation is due to the work of Gilmore and Gomory~\cite{gg} on the one-dimensional cutting stock problem. Its input specifies the different sizes and their multiplicities in binary, whereas the usual bin packing input explicitly lists all items. This distinction matters for running times, because the number of items can be exponential in the length of a cutting stock input. We will use the notation \(\LP_{\mathrm{type}}(I)\) and \(\LP_{\mathrm{sub}}(I)\) when discussing the two LP values separately. In particular,
\(\sum_i a_i\le\LP_{\mathrm{type}}(I)\le\LP_{\mathrm{sub}}(I)\le\OPT(I)\).
The middle inequality follows by aggregating every subset configuration according to numerical sizes.

The \emph{integer round-up property} (IRUP) asserts that \(\OPT(I)=\lceil\LP_{\mathrm{type}}(I)\rceil\). Marcotte~\cite{marcotte} constructed a counterexample and showed that deciding whether the property holds is NP-hard. Caprara, Dell'Amico, D\'iaz D\'iaz, Iori and Rizzi~\cite{caprara} subsequently constructed counterexamples even with relatively small integer bin capacities. Scheithauer and Terno~\cite{st95,st97} formulated and investigated the weaker \emph{modified integer round-up property} (MIRUP),
\[
 \OPT(I)\le \lceil\LP_{\mathrm{type}}(I)\rceil+1.
\]
They presented computational evidence and proved the property for restricted families. A result of Seb\H{o} and Shmonin for at most seven distinct sizes was reported by Eisenbrand, P\'alv\H{o}lgyi and Rothvo\ss~\cite{epr,sebo}; it concerns a bounded number of types, not arbitrary instances. For general integer programs with a fixed number of constraints, Eisenbrand, H\"ahnle, P\'alv\H{o}lgyi and Shmonin~\cite{ehps} studied the complexity of testing additive gaps over varying right-hand sides. They give a polynomial-time test for a specified gap bound when the objective has all coefficients equal to one, and prove NP-hardness for general objectives. This concerns testing families of integer programs, rather than approximating individual bin packing instances. The general MIRUP conjecture stood for decades. OpenAI~\cite{oa} disproved it in September 2026 by constructing arbitrarily large additive gaps, even for the stronger subset relaxation and with at most five items in a bin; the formalized instances also have total volume equal to the LP value.

\paragraph{Approximation algorithms and upper bounds.}
The asymptotic approximation scheme of Fernandez de la Vega and Lueker~\cite{fl} achieves ratio \(1+\varepsilon\) in linear time for fixed \(\varepsilon>0\), in the asymptotic sense that a fixed additive term is allowed. The algorithm of Karmarkar and Karp~\cite{kk} uses grouping, LP solutions and rounding to obtain an additive bound of \(O(\log^2(\OPT+1))\) over the configuration LP optimum. In the case where every item is larger than \(1/4\), the same approach gives an \(O(\log n)\) additive bound.

Eisenbrand, P\'alv\H{o}lgyi and Rothvo\ss~\cite{epr} connected the gap for instances with at most three items per bin to a discrepancy problem concerning three permutations. They also established limitations of a broad class of rounding-up procedures, including the Karmarkar--Karp approach. These are lower bounds on what particular rounding methods can achieve, not constructions of instances whose configuration LP has a gap of order \(\log^2 n\). Rothvo\ss~\cite{roth} overcame this obstruction using discrepancy-based rounding and obtained a polynomial-time algorithm with additive error \(O(\log(\OPT+1)\log\log(\OPT+2))\). Hoberg and Rothvo\ss~\cite{hr} improved the upper bound further: their two-stage packing into containers and bins yields a packing of cost at most \(\LP_{\mathrm{type}}+O(\log(\LP_{\mathrm{type}}+1)+1)\) by a randomized algorithm with expected running time polynomial in the explicitly listed item count (with the standard input arithmetic). In particular, their result is also a structural upper bound on the gap of both configuration relaxations. The question of a constant additive guarantee was highlighted by Williamson and Shmoys~\cite{ws}.

\paragraph{Structural results and restricted input parameters.}
Let \(d\) denote the number of distinct item sizes in an instance. Represent a packing by the integral multiplicities of its configurations, each of which is a vector in \(\mathbb Z_{\ge0}^{d}\) describing the item counts in one bin. Its \emph{support} is the number of different configurations used with positive multiplicity. Eisenbrand and Shmonin~\cite{es} showed, using integer-cone results, that an optimum packing can be chosen with support at most \(2^d\). Jansen, Pirotton and Tutas~\cite{jpt} proved that exponentially many different configurations can indeed be necessary in an optimum packing: there exist instances requiring support \(2^{\Omega(d)}\). On the other hand, Jansen, Ohnesorge and Pirotton~\cite{jop} showed that allowing one additional bin suffices to reduce the support to at most \(33(d+1)+1\). This is an existence result relative to the integral optimum, not an algorithm guaranteeing \(\LP+1\), and hence it does not contradict the unbounded integrality gap.

For high-multiplicity instances with fixed \(d\), Jansen and Solis-Oba~\cite{jso} gave a polynomial-time \(\OPT+1\) algorithm, and also studied a simpler algorithm under the MIRUP assumption~\cite{jsoc}. Goemans and Rothvo\ss~\cite{gr} later obtained polynomial-time exact optimization for every fixed \(d\); Jansen and Klein~\cite{jk} gave a further structural theorem for integer cones and an algorithm parameterized by the number of vertices of the integer configuration polytope. In another parameter regime, Jansen, Kratsch, Marx and Schlotter~\cite{jkms} showed W[1]-hardness of unary bin packing parameterized by the number of bins \(k\), while giving a \(2^{O(k\log^2 k)}+O(n)\)-time algorithm that packs into \(k+1\) bins or decides that \(k\) bins are insufficient. Related techniques are used in makespan scheduling: Jansen and Mastrolilli~\cite{jm} combine rounding and linear and dynamic programming for a fixed number of unrelated machines. Here one allows an increase in makespan, rather than in the number of bins at fixed capacity. These restricted algorithms and structural results do not settle the additive approximation question for unrestricted bin packing.

\paragraph{Hardness and lower bounds on the additive gap.}
The classical strong NP-hardness reduction from 3-Partition distinguishes optimum \(B\) from optimum at least \(B+1\) even if the total size equals \(B\) and all sizes belong to \((1/4,1/2)\)~\cite{gj}. The general absolute approximation ratio cannot be smaller than \(3/2\) unless \(\mathrm P=\mathrm{NP}\), by the two-bin Partition decision problem. Neither of these observations is a growing additive lower bound. OpenAI~\cite{oa} established NP-hardness of distinguishing a packing into \(B\) bins from instances requiring more than \(B+c\) bins, for every fixed integer \(c\ge0\), using items larger than \(1/6\). The subsequent preprints of Song~\cite{song} and Doron-Arad~\cite{da} obtained hardness on the scale \(\log^*\OPT\) (the iterated logarithm, the number of logarithms needed to reduce its argument to at most one). Doron-Arad also gives this lower bound for items arbitrarily close to \(1/3\) and proves a configuration-gap lower bound of order \(\log^*\OPT\) for this class. Yuan and Sun~\cite{ys} investigated exact-volume instances and a reduction preserving additive gaps up to constant factors, and obtained hardness on the iterated-logarithm scale under the exact-volume restriction. Ripatti~\cite{rip} constructed a family using trees of intervals, obtaining the leading coefficient \(1/4\) on the scale \(\F(n)\) for the configuration gap and the coefficient \(1/8\) with exact volume.

Our gap theorem increases the latter lower-bound coefficient by a factor of four, while keeping all sizes distinct and close to \(1/3\). Our hardness theorem improves the scale of the earlier growing additive hardness bounds from the iterated logarithm to \(\F(n)\), with explicit constants and exact volume. In contrast to barriers for particular rounding algorithms, Theorem~\ref{thm:gap} concerns the actual difference between the optimum integral and fractional values, whereas Theorem~\ref{thm:hard} is a complexity-theoretic result applicable even to algorithms that do not use an LP relaxation. The most recent results cited above are public preprints. None is needed as a black box in our proofs.

\begin{table}[htbp]\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}p{.16\linewidth}ccc}\toprule
Result & Kind & Scale & Exact & Distinct & Near\\
 & & & volume & sizes &$1/3$\\\midrule
Karmarkar--Karp~\cite{kk}&Upper bound &$O(\log^2 n)$&--&--&--\\
Eisenbrand et al.~\cite{epr}&Restricted rounding barrier &$\Omega(\log^2 n)$&--&--&--\\
Rothvo\ss~\cite{roth}&Upper bound &$O(\log n\log\log n)$&--&--&--\\
Hoberg--Rothvo\ss~\cite{hr}&Upper bound &$O(\log n)$&--&--&--\\
OpenAI~\cite{oa}&Gap and hardness &Unbounded / any fixed $c$&yes&--&--\\
Song~\cite{song}&Hardness &$\Omega(\log^*\OPT)$&--&--&--\\
Doron-Arad~\cite{da}&Gap / hardness &$\Omega(\log^* n)$&--&--&yes\\
Yuan--Sun~\cite{ys}&Hardness &$\Omega(\log^* n)$&yes&--&yes\\
Ripatti~\cite{rip}&Gap &$ (1/4+o(1))\F(n)$&--&yes&yes\\
Ripatti~\cite{rip}&Gap &$(1/8+o(1))\F(n)$&yes&yes&yes\\\midrule
This paper&Gap &$(1/2-o(1))\F(n)$&yes&yes&yes\\
This paper&Hardness &$\gamma\F(n)$, $\gamma<1/174$&yes&--&yes\\
This paper&Hardness &$\gamma\F(n)$, $\gamma<1/2625$&yes&yes&yes\\\bottomrule
\end{tabular}
\caption{Comparison of additive bounds. A dash means that the indicated restriction is not asserted in this row, not that it is impossible. Upper bounds apply to general inputs and hence also to restricted families. The rounding barrier is not an LP-gap lower bound. Constants are shown when relevant and explicit. The logarithmic scales expressed in $n$ are equivalent for the lower-bound families with $\OPT=\Theta(n)$; Song's general statement is in terms of $\OPT$.}\label{tab:comparison}
\end{table}

\paragraph{Main ideas.}
For the gap result we first construct three lists of numbers: start times, processing times and deadlines. A legal triple describes a job that can be processed between its chosen start and deadline. Organizing these numbers in nested intervals gives a fractional assignment, but any large integral assignment would force too many jobs to pass through the same point. A numerical encoding turns legal triples into bins. By sharing the processing-time list between many distinct pairs of start and deadline lists, we lose fewer triples per additional bin. A separate construction makes the fractional bins full while preserving the lower bound and ensuring distinct sizes.

For the hardness result, we build two trees for every variable of a 3-SAT formula. They have separate start and deadline lists but share resource supplies. A literal can use most of one supply only if its opposite uses most of the other supply. The tree argument forces this choice even when a small number of triples are missing. Clause tests enforce satisfiability. We then convert this intermediate problem to exact-volume bin packing; importantly, the items used for filling the slack in bins are specified without knowing a satisfying assignment. We finally remove size repetitions using a separate transformation.

Section~\ref{sec:geometry} presents the common geometric construction. Section~\ref{sec:gap} proves Theorem~\ref{thm:gap}. Sections~\ref{sec:reduction}--\ref{sec:exact} construct and analyze the reduction, and Section~\ref{sec:distincthard} proves the distinct-size hardness result. Section~\ref{sec:conclusion} summarizes the conclusions.

\subsection*{Notation and terminology}
The following table collects the main quantities used in the two proofs. The symbol $h$ denotes tree height throughout. A literal is a variable or its negation. The subscript $l$ always denotes a literal in the hardness reduction.
\begin{center}\small
\begin{tabular}{p{.17\linewidth}p{.7\linewidth}}\toprule
Symbol&Meaning (section of definition)\\\midrule
$n,\F(n)$&Number of physical bin packing items; gap scale (Section 1)\\
$h,b_r,L,p,U_r$&Tree height, branching factor at depth $r$, slot length, short length, sum of earlier branching factors (Section~\ref{sec:geometry})\\
$T,f,t_r,C_r,D$&Common multiple, number of trees, expansion divisor, retained durations per node, deficiency threshold (Section~\ref{sec:gap})\\
$N,m,R,R_r,S_h$&Variables, clauses, clause positions per block, node positions per block, slots per tree (Section~\ref{sec:reduction})\\
$a_j,q_j,p_i,L_i,H_0$&Two position coordinates, short and long resource values of block $i$, spare deadline and credit magnitude (Section~\ref{sec:reduction})\\
$B,Q,\lambda$&List length, item label score, literal-specific label base (Section~\ref{sec:reduction})\\
$d,\beta_l,E$&Matching deficiency, bad anchors at literal $l$, total charge of unused original anchors (Section~\ref{sec:reduction})\\
$x_l,y_l,\sigma_{>i}$&Used good control and discard credits, slots of later nodes in the two-tree order (Section~\ref{sec:matching})\\
$w,\vartheta,\kappa,\pi$&Type weight, tie value, charge and auxiliary price in the first bin encoding (Section~\ref{sec:exact})\\
$P_0,K'$&Number of catalogue state pairs and augmented list length (Section~\ref{sec:exact})\\\bottomrule
\end{tabular}
\end{center}
A numerical triple is \emph{legal} when its permitted type pattern and coordinate (or signed score) inequality hold. A bin is \emph{feasible} when its size sum is at most one; it is \emph{full} at equality. A legal table triple is \emph{good} if its labels agree as specified in Section~\ref{sec:reduction}. In the last encoding, a bin is \emph{recognized} if it uses three items of role-score sum zero, as defined in Section~\ref{sec:distincthard}; this is a property of that encoding, not an additional capacity constraint. In the first two encodings, a state is a pair of items with opposite coordinates; a token is an item representing a coordinate difference. A catalogue lists candidate triple uses and the associated token chains. These terms will be defined again when their constructions are introduced.

\begin{lemma}[Sorted matching]\label{lem:sorted}
Let $s_1\le\cdots\le s_k$ and $z_1\le\cdots\le z_k$ be two real lists. If for every real $t$ one has $|\{i:s_i\le t\}|\ge |\{i:z_i\le t\}|$, then $s_j\le z_j$ for every $j$.
\end{lemma}
\begin{proof}
If $s_j>z_j$, take $t=z_j$. At least $j$ entries of the second list but at most $j-1$ of the first list are at most $t$, contrary to the hypothesis. Thus pairing the $j$th entries satisfies all the inequalities.
\end{proof}

\begin{lemma}[Generic rational choice]\label{lem:generic}
Let $M$ nonzero affine forms with rational coefficients be given in $d$ variables, and let each variable range in a nonempty open interval with rational endpoints. There is a rational point in the box at which none of the forms vanishes. It can be found with bit length and running time polynomial in the given rational descriptions and $M,d$.
\end{lemma}
\begin{proof}
In each interval $(a_i,b_i)$ take the $M+1$ interior grid points $a_i+j(b_i-a_i)/(M+2)$ for $1\le j\le M+1$. Assign the variables in order. A nonconstant form has a last variable with nonzero coefficient. When that variable is assigned, all its earlier variables have been fixed and later variables do not occur. Exactly one value at most can make this form zero. At most $M$ such forms must be avoided at each step, so at least one grid point remains. Constant nonzero forms need no restriction. Each grid point has polynomial bit length; exact rational evaluation of polynomially many forms at polynomially many points has polynomial cost. This proves the assertion.
\end{proof}

\section{A tree of nested intervals}\label{sec:geometry}

We describe a numerical construction that is used in both proofs. A tree has height \(h\) if the root is at depth zero and every leaf is at depth \(h\). At depth \(r<h\), each internal node has \(b_r\) children. Each internal node is assigned an interval, called its window. A leaf is a window of width zero (a single point). A node with \(b\) children has \(b\) disjoint intervals of equal length \(L\), called slots, one containing each child window. Consecutive slots are separated by a gap of length one. Thus the node has width \(W=b(L+1)-1\).

We construct the windows from the leaves upwards, processing the internal nodes in left-to-right postorder (visit all children from left to right before visiting their parent). Suppose the children of a node have widths \(w_1,\ldots,w_b\). Let \(p\) be a nonnegative integer chosen for this node. In local coordinates, define
\[
 \begin{split}
 L&=p+2b+2+\sum_{i=1}^b w_i,\\
 s_i&=(i-1)(L+1)\quad (1\le i\le b),\\
 o_b&=p+1,\\
 o_i&=o_{i+1}+w_{i+1}+2\quad (i=b-1,\ldots,1).
 \end{split}
\]
Slot \(i\) is \([s_i,s_i+L]\). Its child window is \([s_i+o_i,s_i+o_i+w_i]\). Translate the previously constructed child windows and all their descendants into these locations. Short intervals \([s_i,s_i+p]\) will be used in the reduction.

\begin{lemma}[Geometry of a node]\label{lem:geometry}
Every child window is contained strictly between \(s_i+p\) and \(s_i+L\). Every subinterval of the node of length at least \(L-1/2\) contains an entire child window.
\end{lemma}
\begin{proof}
Since $o_b=p+1$ and $o_i=o_{i+1}+w_{i+1}+2\ge o_{i+1}$, downward induction gives $o_i\ge p+1$ for every $i$. Expanding the recurrence and using $w_j\ge0$ yields
\[
 o_i+w_i=p+1+\sum_{j=i}^b w_j+2(b-i)
 \le p+1+\sum_{j=1}^b w_j+2b-2=L-3.
\]
Thus both endpoints of the child window are strictly between $s_i+p$ and $s_i+L$.

Write \([a,c]\) for a subinterval of the node with \(c-a\ge L-1/2\); all coordinates here are local. Since \(c\le s_b+L\), we have \(a\le s_b+1/2\). The last child's left endpoint is \(s_b+o_b\ge s_b+1\), so at least one child starts no earlier than \(a\). Let \(i\) be the first such child. If \(i=1\), then its right endpoint is at most \(L-3<a+L-1/2\le c\) since \(a\ge0\). If \(i>1\), the distance from the preceding child's left endpoint to child \(i\)'s right endpoint is
\[
 (s_i+o_i+w_i)-(s_{i-1}+o_{i-1})
 =L+1+w_i-(w_i+2)=L-1.
\]
The preceding child starts strictly before \(a\), so child \(i\) ends before \(a+L-1\le c\). In both cases the chosen child starts at or after \(a\) and ends at or before \(c\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.087cm,y=1cm,font=\small]
\definecolor{sea}{RGB}{12,111,113}
\definecolor{ember}{RGB}{163,68,16}
\foreach \s/\z/\e in {0/20/48,49/69/97,98/118/146}{
  \draw[black!55] (\s,0) rectangle (\e,.44);
  \fill[sea!15] (\s,.02) rectangle (\z,.42);
  \draw[sea,thick] (\z,0)--(\z,.44);
  \node[below] at (\s,-.02) {\s};
  \node[below,sea] at (\z,-.02) {\z};
}
\node[below] at (146,-.02){146};
\foreach \a/\b/\lab in {41/45/1,72/88/2,119/119/3}{
 \draw[sea,line width=2.6pt] (\a,.22)--(\b,.22);
 \fill[sea](\a,.22) circle (1.7pt);
 \fill[sea](\b,.22) circle (1.7pt);
 \node[above,sea] at ({(\a+\b)/2},.42){$J_{\lab}$};
}
\draw[ember,thick] (43,1.05)--(43,1.26)--(91,1.26)--(91,1.05);
\node[above,ember] at (67,1.26){Reassigned interval $[43,91]$};
\draw[black!50,densely dotted] (72,.46)--(72,1.25) (88,.46)--(88,1.25);
\end{tikzpicture}
\caption{Local geometry with $p=20$, child widths $4,16,0$ and $L=48$, illustrating the offset formula in isolation. Shading marks the short intervals. The reassigned interval misses the beginning of $J_1$ but contains $J_2$ in full.}
\end{figure}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.68cm,y=.75cm,font=\small]
\draw[thick] (0,0) rectangle (14,.6);
\fill[teal!20] (0,0) rectangle (2,.6);\fill[teal!20] (7.2,0) rectangle (9.2,.6);
\draw (6.8,0)--(6.8,.6) (7.2,0)--(7.2,.6);
\node[above] at (3.4,.6){root slot 1};\node[above] at (10.6,.6){root slot 2};
\node[below] at (7,.0){gap};\node[below] at (1,0){short interval};
\draw[blue,thick] (3.1,.15) rectangle (5.9,.45);\draw[blue,thick] (10.2,.15) rectangle (13,.45);
\draw[blue,dashed] (3.1,.15)--(1.7,-1.5) (5.9,.15)--(6.5,-1.5) (10.2,.15)--(8,-1.5) (13,.15)--(12.8,-1.5);
\foreach \x/\lab in {1.7/1,8/2}{\draw[blue] (\x,-2.05) rectangle +(4.8,.55);\draw[blue] (\x+2.3,-2.05)--+(0,.55);\fill[teal!20] (\x,-2.05) rectangle +(0.65,.55);\fill[teal!20] (\x+2.4,-2.05) rectangle +(.65,.55);\fill (\x+1.6,-1.77) circle(2pt);\fill (\x+4.0,-1.77) circle(2pt);\node[below] at (\x+2.4,-2.05){node \lab};}
\node at (7,1.35){root (postorder 3)};\node[below] at (7,-2.85){Leaves: points inside slots};
\end{tikzpicture}
\caption{Two levels of slots and windows, schematic (not to scale). Enlarged child windows show their own disjoint slots and leaf points. Internal nodes are processed in order 1, 2, 3; the short length at each node exceeds all earlier widths.}\end{figure}

Choose \(p\) at each node strictly greater than every previously constructed width (and any other numerical values specified later in the construction). In particular, all widths and lengths are integers. The length of a newly processed node exceeds the width of every earlier internal node (leaves have width zero and contribute no slots). This includes every proper descendant. In a forest constructed in sequence we may use the same increasing bound between trees, while using a separate local origin zero for each tree. The entire window of an earlier tree is then shorter than even the smallest slot length in a later tree.

Here are two useful consequences of the geometry.

\begin{lemma}[Overlap and earlier starts]\label{lem:prefix}
Let \(U_r=\sum_{i<r}b_i\). At any point other than an endpoint, at most one slot at each depth contains that point. All short intervals \([s_i,s_i+p]\), across all depths of a tree, are disjoint, and none contains a leaf. Suppose a collection of intervals (jobs) has distinct starts taken from slot starts of this tree, and at most \(Q\) of them pass through any point away from their endpoints. For a node of depth \(r\) and slot length \(L\), at most \((Q+1)U_r\) jobs of length at least \(L-1/2\) start strictly before its window.
\end{lemma}
\begin{proof}
Within one node consecutive slot starts differ by $L+1$, so its closed slots of length $L$ are disjoint. At depth zero there is only one window. Inductively, windows at the next depth lie inside distinct slots of their parents; since the parent windows are disjoint, the child windows are disjoint as well. Hence slots of different nodes at the same depth lie inside disjoint windows. A short interval is strictly to the left of the child window in its slot, by Lemma~\ref{lem:geometry}; it is disjoint from all intervals of all descendants. This also proves the statement about leaves.

Consider the unique root-to-node path. Every slot start before the node's window belongs either to an ancestor on this path or to a subtree of a child lying to the left of the path. At depth \(i<r\), there are at most \(b_i\) ancestor slot starts and at most \(b_i-1\) such earlier child windows. The width of each earlier child window is smaller than \(L-1/2\): it precedes the node in postorder, and its integer width is smaller than \(L\). A job starting in such a window and having length at least \(L-1/2\) must extend strictly beyond that window's right endpoint. The finitely many right endpoints of these jobs all strictly exceed the window endpoint. Choose a cut strictly between that endpoint and the smallest of those job endpoints, avoiding all endpoints; every such job crosses it. There are at most \(Q\) of them. Counting the ancestor starts individually and the other jobs by these windows gives at most \(\sum_{i<r}(b_i+Q(b_i-1))\le (Q+1)U_r\).
\end{proof}

\begin{lemma}[Descent through nested windows]\label{lem:descent}
Consider a tree of height $h$ and a fixed collection of job intervals, each of length at least its assigned positive duration. Assume the following selection property: for every path constructed by choosing one job in each successive node window, each with duration at least its node's slot length minus $1/2$ and containing the next child window, there is such a job wholly inside the current internal node window. Assume also that no job endpoint is a leaf. Then some leaf is strictly inside $h$ distinct job intervals.
\end{lemma}
\begin{proof}
Start with the empty path at the root. At an internal node the selection property supplies a job wholly inside its window. Lemma~\ref{lem:geometry} supplies a child whose entire window lies inside that interval. Descend to this child. Every previous job contains the current window and has duration at least its own node's slot length minus $1/2$, which exceeds the integer width of the current proper descendant. Consequently no previous job can be wholly inside the current window, so the newly chosen job is distinct. After $h$ selections, the resulting leaf lies in all $h$ intervals; because it is not an endpoint of any job, it lies strictly inside them.
\end{proof}

\section{The integrality gap}\label{sec:gap}
\subsection{Encoding numerical triples as bins}

A numerical matching consists of disjoint triples of items taken from three lists, each item used at most once. A triple \((s,\ell,e)\) of a start, a nonnegative duration and an end is legal if \(s+\ell\le e\). It defines an interval \([s,e]\) of length at least \(\ell\), not necessarily the actual processing interval. A fractional matching assigns nonnegative weights to legal triples, with total weight at most one on each item. It is perfect if the total weight is one at each item. We also use signed coordinates \((\ell,s,-e)\), where legality means that the sum of the three coordinates is nonpositive.

We will use several pairs of endpoint lists, but only one common list of durations. The following lemma explains how an integral bin packing induces a numerical matching with a controlled number of missing triples.

\begin{lemma}[Encoding a common list]\label{lem:weights}
For an integer \(g\ge1\), consider item classes \(X\) and \(B_i,C_i\) for \(1\le i\le g\). Each item has a rational coordinate \(v\). Assign weights
\[
 w_X=2g+2,\qquad w_{B_i}=i+1,\qquad w_{C_i}=2g+2-i,
 \qquad M=4(g+1).
\]
There are rational sizes arbitrarily close to \(1/3\) and in \((1/4,1/2)\) such that every feasible bin has weight at most \(M+1\). Using both the weight and the feasibility condition, every feasible bin of weight \(M+1\) is a triple \(X,B_i,C_i\) of matching indices. Such a triple fits exactly when its coordinates sum to at most zero, and is full when they sum to zero.
If \(X\) contains \(K\) items, the \(B_i\)'s together contain \(K\) items, and \(|B_i|=|C_i|\) for each \(i\), then a packing in \(K+c\) bins contains at least \(K-Mc\) triples of weight \(M+1\).
\end{lemma}
\begin{proof}
Put \(\delta_X=-2\) and \(\delta_{B_i}=\delta_{C_i}=1\). Choose a positive rational \(\rho\) with \(|\rho v|<1/10\) for every coordinate. Define the size of an item of class weight \(w\), offset \(\delta\) and coordinate \(v\) to be
\[
 a=\frac13+\eta\bigl(10(3w-M-1)+\delta+\rho v\bigr),
\]
where \(\eta>0\) is a sufficiently small rational chosen uniformly for all items. This puts all sizes in the required interval. Hence a bin contains at most three items, and each bin with at most two items has weight at most \(2w_X=M\). In a triple of total weight greater than \(M+1\), the sum of the leading terms is at least 30, which exceeds the possible negative contribution of the offsets and scaled coordinates. It does not fit.

At weight \(M+1=4g+5\), two \(X\)'s plus any third item have weight at least \(4g+6\). A triple without \(X\) has offset sum three and cannot fit. With one \(X\), the two other weights must sum to \(2g+3\). Two \(B\)'s have sum at most \(2g+2\), and two \(C\)'s have sum at least \(2g+4\); thus one of each is required. Their sum equals \(2g+3\) precisely when their indices agree. Both leading terms and offsets sum to zero on such a triple. The remaining size deviation is \(\eta\rho\) times the coordinate sum.

For the last assertion, total weight equals \((M+1)K\), since \(w_{B_i}+w_{C_i}=2g+3\) for every \(i\). Let \(K-r\) be the number of feasible triples of weight \(M+1\) in the packing. There are \(c+r\) other bins, each of weight at most \(M\). Consequently
\[
 (M+1)K\le(M+1)(K-r)+M(c+r)=(M+1)K-r+Mc.
\]
Rearrangement gives \(r\le Mc\). Exactly \(r\) items of \(X\), \(r\) items from the combined \(B\) classes and \(r\) items from the combined \(C\) classes lie outside the weight-\(M+1\) triples.
\end{proof}

\subsection{Construction of the lists and their fractional matching}

We first describe the construction with general integer parameters. Choose a large height \(h\), positive integers \(t_0,\ldots,t_{h-1}\), and a common multiple \(T\) of all of them. We construct \(f=T\) trees of the same ordered shape, each of height \(h\); their numerical coordinates differ because we keep the running maximum of widths when constructing successive trees. For the moment suppose that \(b_r\) is divisible by \(t_r\).

For each slot at depth \(r\), create one row \((s,L,s+L)\) and give it \(T/t_r\) identical copies for the following grouping operation. Sort each of the three expanded columns independently, keeping the rows' identities. Identify a slot by its path of child indices and its index in the node; identify an expanded row also by its copy index. Break ties in every column by the same lexicographic order of these identifiers in every tree. Partition each sorted column into consecutive groups of \(T\) entries. In the first two columns replace each group by its minimum (one physical item); in the last column replace it by its maximum (one physical item). The number of original slot copies is divisible by \(T\), because each node contributes \(b_r T/t_r\) copies. Thus the three lists in each tree have equal length \(k\). Each duration group lies within a node, since distinct nodes have distinct lengths and the expanded count at each node is a multiple of \(T\).

\begin{lemma}[Correspondence of the grouped lists]\label{lem:correspond}
For trees with the same ordered shape, branching factors and expansion factors, the three grouping operations induce the same partitions of expanded row identifiers. In particular, the multiplicity of each ordered pair of retained start and end representatives is the same in all trees.
\end{lemma}
\begin{proof}
For starts, the start of a parent slot precedes every slot start inside its child window, and slots in distinct sibling subtrees are ordered left to right. For ends, the end of a parent slot follows every slot end inside its child window, while the same left-to-right order applies to distinct sibling subtrees. These comparisons determine each strictly ordered list from the tree shape. Durations are ordered by the postorder of the nodes, because a later node has length greater than every earlier node's width; within a node all durations coincide. The fixed rule for resolving ties determines the same order of expanded identifiers for every tree. Groups are consecutive blocks of $T$ identifiers, so their partitions agree. A pair of endpoint groups occurs together in exactly the number of row identifiers belonging to both groups, which is independent of the tree. 
\end{proof}

For every original expanded row retain the identities of the three representatives that replace its entries. These representatives satisfy the numerical inequality: the start and duration did not increase, and the end did not decrease. Give this triple weight \(1/T\). Every representative occurs in exactly \(T\) expanded rows and hence has total fractional weight one. Rows with the same triple of representative items are still counted separately. This proves that the three grouped lists have a perfect fractional matching.

For example, if \(T=t_r=2\) at a node with two slots of length \(L\), their starts are \(0,L+1\) in local coordinates and their ends are \(L,2L+1\). If these are the two entries of their respective groups, the retained row is \((0,L,2L+1)\). The two original rows each give weight \(1/2\) to the same legal triple. Its slack, defined as \(e-s-\ell\), is \(L+1\).

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,>=stealth]
\node[align=center] at (0,1.25){Original rows\\$(s,\ell,e)$};
\node[draw,align=center] (a) at (0,0){$0, L, L$\\$L+1,L,2L+1$};
\node[align=center] at (4,1.25){Expand ($T/t_r=1$)\\and sort columns};
\node[draw] (b) at (4,0){$\begin{array}{ccc}0&L&L\\L+1&L&2L+1\end{array}$};
\node[align=center] at (8,1.25){One group of $T=2$\\min / min / max};
\node[draw] (c) at (8,0){$(0,L,2L+1)$};
\draw[->] (a)--(b);\draw[->] (b)--(c);
\node[align=center] at (4,-1.1){Each original row contributes weight $1/2$\\to the same retained triple.};
\end{tikzpicture}
\caption{The grouping example. Expansion duplicates rows when $T/t_r>1$; sorting and grouping take place independently in each column.}\end{figure}

The original grouped durations of all \(f\) trees are put into a single class \(X\). The starts and negated ends of tree \(i\) are put into \(B_i,C_i\), respectively. We use one additional pair of classes \(B_g,C_g\), where \(g=f+1\), to construct full fractional triples. The following subsection gives this operation in detail. It also ensures that all item sizes are distinct.

\subsection{Making every fractional triple full and every size distinct}\label{sec:gapfull}
The following four steps establish the following proposition. Thresholds are numbers $\theta_L$ assigned to original slot lengths $L$.
\begin{proposition}\label{prop:full}
The grouped lists can be extended to lists of equal total length $K\le fk(1+2T^2(2T+1))$ with distinct coordinates within each class and a perfect fractional matching using only zero-sum triples. For every original slot length $L$ there is a threshold $\theta_L\in(L-1/2,L-1/4)$ such that in every legal auxiliary triple $(x,-u',v)$, $x\ge\theta_L$ implies $u'\ge\theta_L$. The new coordinates have polynomial total bit length in the expanded construction size.
\end{proposition}
\begin{proof}
First decrease each retained end by a distinct rational in \((0,1/100)\), globally over all trees. Decrease each retained duration by a distinct rational in \((2/100,3/100)\). Keep all starts unchanged. These changes make every original grouped row have strictly positive slack: the duration decreases by more than the end does. Originally all endpoints and durations were integers. Hence perturbed ends in different physical items have distinct fractional parts, and perturbed durations have fractional parts in a disjoint interval. Within each tree, each retained start is distinct, because original slot starts were distinct and the copies of one start form a consecutive run of at most \(T\) entries in the sorted list, containing at most one beginning of a group. The analogous argument applies to the retained ends.

\paragraph{Step 1: replace a row by a sequence of equalities.}
Consider one occurrence of an expanded row with representatives \((s,\ell,e)\) after perturbation and slack \(\sigma=e-s-\ell>0\). Choose two positive rationals \(\alpha,\beta\) with \(\alpha+\beta=\sigma/T\). Starting at \(u_0=\ell\), form \(2T\) increasing points using \(T\) increments of size \(\alpha\) followed by \(T\) increments of size \(\beta\). Thus \(u_{2T}=\ell+T(\alpha+\beta)=e-s\). Supply one token (an item of class \(C_g\)) of each coordinate \(\alpha,\beta\). For each new point \(u\) create a pair of items with coordinates \(u,-u\) in \(X,B_g\), respectively. Such a pair is called a state, and its positive coordinate is called its center.

Choose the parameters so that all interior centers and original durations are distinct; also avoid the final centers determined in advance by the endpoints. This is possible: each interior center of a row is a nonconstant affine function of that row's free parameter \(\alpha\), and the points along a row are strictly increasing. All final centers \(e-s\) for different physical endpoint pairs are distinct (within a tree, starts are distinct integers; across trees, ends have globally distinct fractional parts). A final center cannot equal an original perturbed duration because their fractional parts lie in disjoint intervals. Repeated occurrences of the same endpoint pair share a single final state. Make all positive tokens distinct as well by avoiding finitely many values of each parameter.

Use weight \(1/T\) on each consecutive triple \((u_{j-1},-u_j,u_j-u_{j-1})\) in classes \(X,B_g,C_g\), and on the final triple \((u_{2T},s,-e)\) in classes \(X,B_i,C_i\). Every triple is an equality. Each of the two supplied tokens is used exactly \(T\) times with weight \(1/T\), so is covered with weight one. Every original duration and every endpoint is also covered with weight one because there were \(T\) expanded occurrences at its representative. At an interior state both items are covered with weight \(1/T\). At a final state shared by \(m\) occurrences both receive weight \(m/T\), with \(1\le m\le T\) by the total number of occurrences at its start. It remains to cover the unused fractions of these states.

\paragraph{Step 2: complete the coverage of the states with distinct tokens.}
By Lemma~\ref{lem:correspond}, endpoint pairs have identical multiplicities in all trees. Interior centers are indexed by the expanded row and the step on its chain, and final centers by the endpoint pair. Hence each group of \(T=f\) corresponding centers, one from each tree, has the same number \(m\) of occurrences at each center (\(m=1\) at an interior center).

For a group of corresponding centers, construct a directed graph on vertices \(0,1,\ldots,2T\). On vertices \(1,\ldots,2T\), include every forward cyclic step of size \(1,\ldots,T\) (indices are reduced cyclically to this range). Each such vertex has indegree and outdegree \(T\). Select \(T-m\) of the edges \(i\to i+T\), \(1\le i\le T\), and replace each selected edge by the two edges \(i\to0\) and \(0\to i+T\). The selected edges have disjoint endpoints, so the resulting graph has no loops or parallel edges. Its indegree and outdegree at vertex zero are both \(T-m\); all other degrees are unchanged.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth,font=\small,scale=.85]
\foreach \i in {1,...,6}{\node[circle,draw,inner sep=3pt] (v\i) at ({90-60*(\i-1)}:2.1){\i};}
\node[circle,draw,inner sep=3pt] (v0) at (0,0){0};
\foreach \i in {1,...,6}{\pgfmathtruncatemacro{\j}{mod(\i,6)+1}\draw[->,gray] (v\i)--(v\j);\pgfmathtruncatemacro{\j}{mod(\i+1,6)+1}\draw[->,gray!70,bend left=12] (v\i) to (v\j);}
\draw[->,gray,bend left=14] (v3) to (v6);\draw[->,gray,bend left=14] (v6) to (v3);
\draw[->,gray,bend left=14] (v4) to (v1);\draw[->,gray,bend left=14] (v5) to (v2);
\draw[->,very thick,blue] (v1)--(v0);\draw[->,very thick,blue] (v2)--(v0);\draw[->,very thick,blue] (v0)--(v4);\draw[->,very thick,blue] (v0)--(v5);
\node[align=left] at (5,0){$T=3$, $m=1$\\Reroute $1\to4$ and $2\to5$\\through vertex 0.\\$\deg^+(0)=\deg^-(0)=2$.\\Other degrees are 3.};
\end{tikzpicture}
\caption{The directed graph used at corresponding centers. Gray arrows are unchanged cyclic edges; blue arrows replace the two selected edges.}\end{figure}

Choose small rational numbers \(z_0=0,z_1,\ldots,z_{2T}\), common to this group of centers. At each center \(u\), create paired states of coordinates \(u+z_j,-u-z_j\), \(0\le j\le2T\), with the original state corresponding to \(j=0\). For each directed edge \(i\to j\) supply exactly one token of coordinate \(z_j-z_i\) in \(C_g\), shared across the \(T\) centers. At each center put weight \(1/T\) on the triple
\[
 (u+z_i,-u-z_j,z_j-z_i).
\]
This again has coordinate sum zero. Every edge token is covered with weight one, once at each center. Vertex zero obtains additional coverage \((T-m)/T\) at both items, and every other state obtains coverage one at both items, by the respective outdegrees and indegrees. Therefore the fractional matching is now perfect and consists of equalities only.

All offsets can be selected so that the new state coordinates and all tokens within their respective classes are distinct. For each distinct directed edge, \(z_j-z_i\) is a distinct nonzero affine linear form in the independent offsets (with \(z_0=0\)). Distinct centers give different constants for the state coordinates; for a single center different offset indices give different forms. Thus all unintended equalities, including coincidences with previously fixed coordinates, exclude only proper affine hyperplanes. Lemma~\ref{lem:generic} supplies rational parameters in any sufficiently small rational open box outside their finite union.

\paragraph{Step 3: length thresholds and the sign of a token.}
The graph construction may produce negative tokens. We must ensure that these cannot lead to a violation of the duration counts used in the integral lower bound. Before selecting the offsets, choose for each original node length \(L\) a rational threshold \(\theta_L\in(L-1/2,L-1/4)\) different from all original perturbed durations and all centers. Let \(d_0>0\) be the minimum absolute distance from any of these thresholds to any of these numbers. Use offsets of absolute value smaller than \(\min\{d_0/10,1/100\}\). Then a shifted state has the same side of each threshold as its center. The only negative tokens can be graph tokens $z_j-z_i$, since $\alpha,\beta>0$. Thus $|z_j-z_i|<2d_0/10=d_0/5$. If $x$ and $u'$ are on opposite sides with $x>u'$, the separation is
\[
 x-u'\ge(\theta_L+d_0-d_0/10)-(\theta_L-d_0+d_0/10)=9d_0/5>d_0/5.
\]

Consequently, in a legal auxiliary triple \((x,-u',v)\), if \(x\ge\theta_L\), then \(u'\ge\theta_L\). Otherwise the gap \(x-u'\) is too large to be canceled by a negative token. Positive tokens cannot cancel a positive difference at all. Notice also that the original perturbed durations at least \(\theta_L\) are exactly the original integer durations at least \(L\). Earlier node widths are at most \(L-1<\theta_L\).

\paragraph{Step 4: item counts and the bin encoding.}
A tree has \(kT\) expanded row occurrences and contributes at most \(2kT^2\) centers. Replacing centers by states on the graph gives at most \(2fkT^2(2T+1)\) paired states in all trees. There is one item in \(B_g\) per state. There are equally many tokens in \(C_g\), because the perfect fractional matching uses both classes together and covers every item with weight one. In total the three columns have equal length
\[
 K\le fk\bigl(1+2T^2(2T+1)\bigr).
\]
Apply the encoding of Lemma~\ref{lem:weights} with \(g=f+1\). Its equalities become full bins. The fractional packing is perfect on physical items, so total size and both configuration LP values equal \(K\). The sizes are distinct: all coordinates within each class are distinct, and the weights for different classes in the lemma are distinct and dominate the offsets and scaled coordinates.

We can increase \(K\) by any nonnegative integer by adding distinct triples \((\xi,-3\xi,2\xi)\) in \(X,B_g,C_g\), for sufficiently small positive rational \(\xi\) avoiding all existing coordinates in the respective classes. These triples are full bins after encoding. Choose \(\xi\) so that all their coordinates have absolute value below every threshold and the added states do not affect the threshold implication just proved. This padding preserves the exact fractional packing and the duration-count argument below.

The polynomial encoding length follows from Lemma~\ref{lem:generic} and the explicit rational grids for the initial perturbations and thresholds. This completes the proof of the proposition.
\end{proof}

\subsection{Lower bound on integral packings}

We now specify the branching factors. Define \(P=\sum_{i=0}^{h-1}1/t_i\) and \(D=h-\lceil P\rceil-1\), assuming \(h\) and the \(t_i\)'s are chosen such that \(D>0\). Put
\begin{equation}\label{eq:branchgap}
 C_0=fD,\qquad b_i=t_i C_i,\qquad C_{i+1}=C_i+(h-i+1)b_i\quad(0\le i<h).
\end{equation}
Here \(C_i=b_i/t_i\) is the number of retained duration items contributed by one node at depth \(i\). All these quantities are integers, and $b_i=t_i C_i$ explicitly discharges the divisibility assumption in the grouping construction. The recurrence bounds the number of jobs starting before a current node; see the inductive selection of jobs in Lemma~\ref{lem:gaplower}.

\begin{lemma}\label{lem:gaplower}
The constructed instance satisfies $\OPT\ge K+fD/[4(f+2)]$, including after any padding by full auxiliary triples from Section~\ref{sec:gapfull}.
\end{lemma}
\begin{proof}
Suppose an integral packing uses \(K+c\) bins. Let \(K-r\) be the number of triples of weight \(M+1\) from Lemma~\ref{lem:weights}. That lemma gives \(r\le4(f+2)c\). We prove that \(r\ge fD\).

Assume instead \(r<fD\). For each tree \(i\), let \(d_i\) be \(k\) minus the number of weight-\(M+1\) triples using \(B_i,C_i\). Since these classes both contain \(k\) items and the auxiliary classes also have equal counts, \(\sum_{i=1}^f d_i\le r\). Thus one tree, say tree \(j\), has \(d_j<D\).

\emph{Duration counts.} Read each weight-\(M+1\) triple using an original tree's endpoints as a job from its start to its (perturbed) end, with duration given by its actual class-\(X\) coordinate. This interval has length at least that duration. Fix any threshold \(\theta_L\) defined in the preceding construction. Across all trees, the number of such jobs of duration at least \(\theta_L\) is at least the number of original duration items at least \(\theta_L\), minus \(r\). To see this, count all items of \(X\) at least \(\theta_L\). At most \(r\) are not in weight-\(M+1\) triples. Each of the remaining ones in an auxiliary triple must use a distinct state from \(B_g\) whose absolute paired coordinate is at least \(\theta_L\), by Step 3 in Section~\ref{sec:gapfull}. The number of these auxiliary partners is exactly the number of additional state items of \(X\) at least \(\theta_L\); the padding items are below the threshold. Subtracting these possible uses cancels the extra states, and proves the asserted lower bound.

\emph{Overlap bound in tree \(j\).} At a cut away from endpoints let \(a\) and \(e\) denote the numbers of expanded slot starts and expanded slot ends to the left before grouping or perturbation. Since at most one slot at each depth contains the cut, Lemma~\ref{lem:prefix} gives \(a-e\le TP\). A group of $T$ starts has its minimum on the left exactly when its first entry lies among the first $a$ entries, giving $\lceil a/T\rceil$ representatives. A group of ends has its maximum on the left exactly when its last entry lies among the first $e$ entries, giving $\lfloor e/T\rfloor$ representatives before perturbation and at least that many afterward. At most \(d_j\) of those ends are not used in the tree's matching. The number of jobs crossing the cut is the number of used starts to the left minus the number of used ends to the left, because at a cut avoiding endpoints, a used start on the left contributes one to this difference unless its matched end is also on the left; a used end on the left always has its matched start on the left. It is at most
\begin{equation}\label{eq:gapoverlap}
 \lceil a/T\rceil-\lfloor e/T\rfloor+d_j
 \le \lceil P\rceil+1+d_j\le h-1.
\end{equation}
For the middle inequality, write \(e/T=q+\beta\), with integer \(q\) and \(0\le\beta<1\); then \(\lceil a/T\rceil-q\le\lceil P+\beta\rceil\le\lceil P\rceil+1\). The last inequality uses \(d_j\le D-1\) and the definition of \(D\).

\emph{Inductive selection of jobs.} We start with the root window of tree \(j\). At depth \(r'\) along the path, assume that one job has been chosen at each smaller depth and that its interval contains the current node's whole window. We show that there is a further job of duration at least \(\theta_L\), where \(L\) is the current node's slot length, with its interval entirely inside this window.

Let \(A\) be the number of original retained durations belonging to nodes of tree \(j\) that are later than the current node in postorder. The total number of original durations at least \(\theta_L\), over all trees, is
\[
 (f-j)k+C_{r'}+A.
\]
Indeed all earlier nodes have widths, and hence lengths, smaller than the threshold; all later nodes have integer lengths strictly greater than \(L\), and the current node contributes \(C_{r'}\) durations. Earlier trees cannot contain a job this long, since their entire widths are smaller than \(\theta_L\) and all their endpoints are within their windows. Later trees can take at most \((f-j)k\) jobs. The duration-count inequality therefore leaves at least \(C_{r'}+A-r\) long jobs in tree \(j\).

At most \(A\) retained ends are to the right of the current window. Before grouping, every such end belongs to a later node, which contributes a number of expanded entries divisible by \(T\). The ends to the right form a suffix of the sorted expanded list, and at most \(AT\) such entries exist. Taking the maximum of each group of \(T\) yields at most \(A\) representatives in that suffix. Moving ends to the left cannot increase this number. Removing these jobs leaves at least \(C_{r'}-r\) long jobs ending no later than the window's right endpoint.

Next count the jobs starting strictly before the window, using the inductively chosen path. For each strict ancestor at depth \(i<r'\), there are at most \(b_i\) slot starts and at most \(b_i-1\) earlier sibling windows off this path. Each such window is narrower than \(\theta_L\), so any long job starting inside it crosses a cut just to its right. This cut can be taken in the ancestor's window. The \(i\) jobs previously selected at the smaller depths all contain that ancestor window and therefore cross this cut as well. They are distinct from the jobs starting inside the earlier sibling window: their durations exceed the ancestor's entire width, and their intervals contain the ancestor, so they cannot start in a strictly interior sibling window. By~\eqref{eq:gapoverlap}, at most \(h-1-i\) other jobs cross the cut. Including the possible ancestor starts, the total number of long jobs starting before the current window is bounded by
\begin{align*}
 \sum_{i<r'} \bigl(b_i+(h-1-i)(b_i-1)\bigr)
 &\le\sum_{i<r'}(h-i+1)b_i\\
 &= C_{r'}-fD.
\end{align*}
The equality follows by summing recurrence~\eqref{eq:branchgap}. For the root the sum is empty, as required. Thus at least \(C_{r'}-r-(C_{r'}-fD)=fD-r>0\) of the long jobs are entirely inside the window.

Choose one of them. This establishes the selection property of Lemma~\ref{lem:descent}; explicitly, Lemma~\ref{lem:geometry}, since its duration is at least \(\theta_L>L-1/2\), supplies an entire child window contained in its interval. Continue in this child. The newly selected job differs from all earlier ones, whose durations exceed the entire current window. This proves the induction until a leaf is reached. The \(h\) selected jobs all contain the final leaf, strictly in their interiors: every leaf lies strictly inside its ancestor slots, and none of the retained starts (integers) equals a leaf position; the perturbed ends are nonintegers. Thus some cut at that leaf is crossed by \(h\) jobs, contradicting~\eqref{eq:gapoverlap}. We conclude \(r\ge fD\), and hence \(c\ge fD/[4(f+2)]\).
\end{proof}

\subsection{Choice of parameters and the asymptotic gap}

Choose the integer \(h\) large enough for the subsequent estimates. Let \(l=\log h\) and, for \(0\le i<h\), set
\[
 t_i=\left\lceil\min\{l^2,Hl/(h-i)\}\right\rceil,\qquad
 T=(\lceil l^2\rceil)!,\qquad f=T .
\]
The factorial is a common multiple of every \(t_i\). Use \(P,D\) and the branching factors defined in~\eqref{eq:branchgap}. The following estimates give the more precise term in Theorem~\ref{thm:gap}.

\begin{lemma}\label{lem:asymptgap}
Let \(n_h=3fk(1+2T^2(2T+1))\) be the upper bound on the number of items constructed before padding. As \(h\) tends to infinity,
\[
 P=\frac{h}{2\log h}+O\left(\frac{h}{(\log h)^2}\right),\qquad
 \log n_h=\frac{h^2}{2}(\log h+\log\log h+o(1)).
\]
\end{lemma}
\begin{proof}
Before the cap and rounding, the reciprocal of the depth parameter at depth \(i\) would be \((h-i)/(Hl)\). Rounding an integer denominator up changes its reciprocal by at most \(1/l^2\), since the denominator is at least \(l\); capping the denominator at \(l^2\) increases its reciprocal by at most \(1/l^2\). Hence summing over \(h\) depths,
\[
 P=\frac{1}{Hl}\sum_{j=1}^{h}j+O(h/l^2)
 =\frac{h}{2l}+O(h/l^2).
\]
In particular \(D=h-h/(2l)+O(h/l^2)>0\) for large \(h\).

There are \(\prod_{j<i} b_j\) nodes at depth \(i\), each contributing \(C_i\) retained durations. Hence \(k=\sum_{i=0}^{h-1} C_i\prod_{j<i} b_j\). The last term is the largest, and the sum is between that term and \(h\) times that term. Since \(b_i=t_i C_i\), the last term is \(\prod_{i=0}^{h-1} b_i/t_{h-1}\). Taking logarithms and using the recurrence \(C_{i+1}=C_i(1+(h-i+1)t_i)\) gives
\[
 \log k=h\log C_0+\sum_{i=0}^{h-2}(h-1-i)\log(1+(h-i+1)t_i)
 +\sum_{i=0}^{h-2}\log t_i+O(\log h).
\]
Here \(\log T=O(l^2\log l)\), \(\log C_0=\log(fD)=O(l^2\log l)\), and \(\log t_i=O(\log l)\). The initial, final and prefactor terms in \(\log n_h\) are therefore \(o(h^2)\).

For depths with \(h-i\ge h/l\), the cap is inactive and \(t_i=Hl/(h-i)+O(1)\). It follows uniformly that \(1+(h-i+1)t_i=Hl(1+O(1/l))\). The logarithm is \(l+\log l+O(1/l)\). For the remaining depths, the total weight \(\sum(h-1-i)\) is \(O(h^2/l^2)\), and their logarithms are \(O(l)\). Their contribution, and the contribution obtained by replacing them by \(l+\log l\), are both \(o(h^2)\). Finally \(\sum_{i=0}^{h-2}(h-1-i)=h(h-1)/2\). Substituting proves the stated formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
For the desired number \(n\) of items choose the largest integer \(h\) (among sufficiently large heights) for which \(n_h\le n-11\). This exists when \(n\) is sufficiently large, and \(h\to\infty\) with \(n\). The estimate in Lemma~\ref{lem:asymptgap} holds at \(h\) and at \(h+1\), where the upper bound exceeds \(n-11\) by maximality. Consequently
\[
 2\log n=h^2(\log h+\log\log h)+o(h^2).
\]
The function \(x^2(\log x+\log\log x)\) is strictly increasing for \(x>e\). Its derivative is \(2x(\log x+\log\log x)+x(1+1/\log x)\), asymptotic to \(2x\log x\). The preceding estimate first gives \(x/h\to1\), by comparison at constant multiples of \(h\), and then the mean-value theorem gives \(h=x+o(x/\log x)\). Also \(x\sim2\F(n)\), by taking logarithms of the defining equation, which gives \(\log x\sim(\log\log n)/2\).

If \(3\mid n\), pad by the full auxiliary triples in Section~\ref{sec:gapfull} to get exactly \(n=3K\) items. Lemma~\ref{lem:gaplower}, \(T=f\to\infty\) faster than \(\log h\), and the estimate for \(P\) give
\[
 \OPT-\LP\ge\frac{fD}{4(f+2)}
 =\frac h4-\frac{h}{8\log h}+O\left(\frac{h}{(\log h)^2}\right)
 =\frac x4-\left(\frac18+o(1)\right)\frac{x}{\log x}.
\]

If \(n\equiv1\pmod3\) reserve seven items; if \(n\equiv2\pmod3\) reserve eleven items. Pad the main construction to the remaining multiple of three. For the reserved items use sizes \(1/3+\xi j\) with \(j=-3,\ldots,3\), or \(j=-5,\ldots,5\), respectively. Choose \(\xi>0\) small rational to meet the size restriction and avoid the old sizes. No old size is exactly \(1/3\): in Lemma~\ref{lem:weights} the integer leading term is a multiple of ten, the offset is either \(-2\) or one, and the last term has absolute value less than \(1/10\).

For seven items give each triple \((-j,0,j)\), \(1\le j\le3\), weight \(1/3\); give \((-3,1,2)\) and its negative weight \(2/3\) each. For eleven items give
\[
 (-5,0,5),\ (-5,1,4),\ (-5,2,3),\ (-4,-1,5),\ (-3,-2,5)
\]
weight \(1/3\) each and give \((-4,1,3),(-3,-1,4),(-2,0,2)\) weight \(2/3\) each. Every index has total coverage one and every displayed triple sums to zero, so these are full fractional triples. Deleting all reserved items from an integral packing yields a packing of the old instance in no more bins. The LP value increases by at most \(11/3\); hence the gap decreases by at most this constant, absorbed into the error term. This proves the asserted inequalities for all sufficiently large \(n\).

For completeness, all choices can be realized using polynomially many bits. The running maximum of integer widths grows at each node by at most a polynomial factor in the number of slots already specified and the branching factor. There are at most polynomially many nodes and slots in \(n\) (indeed their expanded counts are at most \(fkT\), and \(T\le n\)). Thus all integer coordinates have polynomial bit length. The endpoint and duration perturbations can be chosen on rational grids of polynomial cardinality in the number of items. For each row the parameter \(\alpha\) is chosen from a grid of more candidate fractions of \(\sigma/T\) than the number of forbidden equalities in Step 1. Each exclusion forbids at most one candidate. A common denominator for these choices can be taken as the product of the polynomially many denominators, which still has polynomial bit length. Thresholds can likewise be selected on grids avoiding the finite set of centers; \(d_0\) has polynomial bit length. For the offsets apply Lemma~\ref{lem:generic} in the prescribed small box; the number of pairwise coordinate comparisons is polynomial. The padding and final rescaling can be chosen by the same finite-exclusion rule. No discretization of the entire coordinate range is needed. This completes the construction and encoding-length proof.
\end{proof}

\section{Reduction from 3-SAT: the numerical matching problem}\label{sec:reduction}

We now prove Theorem~\ref{thm:hard}. First we construct three lists of signed numerical coordinates. A matching of triples from specified types of items will encode a truth assignment. Then we give an encoding as bin sizes and construct full fractional packings for both satisfiable and unsatisfiable formulas. The construction is algorithmic; the truth assignment is used only in proving completeness, never in generating the instance.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small, every node/.style={draw,rounded corners,align=center,inner sep=5pt},>=stealth]
\node (sat) at (0,0) {3-SAT};
\node (mat) at (4,0) {Table matching\\Sections~\ref{sec:reduction}--\ref{sec:matching}};
\node (slack) at (4,-1.3) {Common slack pieces\\and state chains};
\node (rep) at (0,-2.6) {First encoding\\Repeated sizes};
\node (dist) at (8,-2.6) {Transversal encoding\\Distinct sizes};
\node (hard) at (4,-3.9) {Additive hardness\\Exact volume};
\draw[->] (sat)--(mat);\draw[->] (mat)--(slack);\draw[->] (slack)--(rep);\draw[->] (slack)--(dist);\draw[->] (rep)--(hard);\draw[->] (dist)--(hard);
\end{tikzpicture}
\caption{The order of the reduction. Both branches use the same numerical matching and the same assignment-independent slack construction.}\end{figure}

\subsection{Parameters, positions and trees}

Let the input be a 3-SAT formula on \(N\) variables with \(m\) distinct clauses, each involving three distinct variables. This form of 3-SAT is NP-complete: remove tautological or repeated clauses; for any clause with fewer than three distinct literals, introduce enough fresh variables to extend it to three and replace it by all sign choices on those variables. The conjunction of the resulting clauses is satisfiable exactly when the original clause is. An empty clause can be treated by a fixed unsatisfiable instance. Thus \(m=O(N^3)\). We allow variables that do not occur in any clause and may pad the formula by unused variables to handle finitely many small values of \(N\).

Fix a rational \(0<\tau<1/10\), set \(\delta=\tau/100\), and let \(A_0=\lceil10/\delta\rceil\). Let \(L_0\) be a positive integer constant large enough that
\begin{equation}\label{eq:Lchoice}
 3L_0(1-\delta-1/(3+\tau))>2L_0+1/(3+\tau).
\end{equation}
Such an integer exists since \(1-3\delta-3/(3+\tau)>0\). Put \(R=L_0N\). We choose an integer height \(h\ge100\) later as a function of \(N\).

Every literal has a tree of height \(h\) as in Section~\ref{sec:geometry}. All trees have the same ordered shape, with branching factors and repetition counts
\[
 U_r=\sum_{i<r}b_i,\qquad R_r=A_0(1+U_r),\qquad b_r=hR_r\quad(0\le r<h).
\]
We construct two numerical versions of this tree: a positive-sign tree followed in the same postorder computation by a negative-sign tree. Every variable uses exactly these two versions in its own local coordinate system; the two signs have different ranges of slot lengths. Let \(S_h=\sum_{i=1}^{h}\prod_{r=0}^{i-1}b_r\) be the number of slots in one tree.

The numerical construction uses a global ordered list of positions. First put one block of \(R\) positions for every clause, present only at the three literals of that clause. Then put one block of \(R_r\) positions for each node at depth \(r\) in the two-tree postorder, present at all $N$ literals of that sign, one literal per variable; the same two numerical trees are reused by all variables. We number all positions by \(j=1,\ldots,J\). The set of positions present at a literal is its subsequence of this global order. Every literal has positions at its own tree nodes, so this subsequence is nonempty.

A block \(i\) is given two positive integer resource values \(p_i<L_i\), called its short and long values. Maintain an integer maximum \(M_0\), initially zero, of all earlier values and widths. Put \(p_i=M_0+1\). For a clause let \(L_i=p_i+1\). For a node use the geometry of Section~\ref{sec:geometry} with parameter \(p=p_i\) to define \(L_i\) and the node's width (the children have been constructed already). Let \(a_j,q_j\) be two values for each position of the block, computed as follows:
\[
 a_j=q_{j-1}+2L_i+1,\qquad q_j=a_j+L_i-p_i .
\]
At the first position of a block, use the previous \(M_0\) instead of \(q_{j-1}\). Update \(M_0\) after the block to include its resource values, node width if any, and all \(q_j+p_i\). At the end put \(H_0=2M_0+2\). Translate node coordinates inside their parent windows as in Section~\ref{sec:geometry}, using local origin zero for each tree. If a slot starts at \(s\), its ordinary deadline is \(z=s+p_i\). All slot starts, ordinary deadlines, and long completions \(s+L_i\) are less than \(H_0\).

Two properties of this ordering are important. First, a row value \(a_j\) or \(q_j\) at a later position exceeds \(q_k+p_{i(k)}\) at an earlier position \(k\); inside a block this follows from \(2L_i+1>p_i\), and across blocks from the maximum. Here \(i(k)\) denotes the block containing position \(k\). Second, a resource value of a later block exceeds every \(q_j+p_i\) of an earlier block, by the choice of its short value. The long duration in a later node exceeds the width of every earlier node, including nodes of the earlier sign tree.

\subsection{The three lists}

A \emph{table matching} will consist of disjoint triples, one item from each of three lists, using only the five type patterns in Table~\ref{tab:patterns}. Each item has a type, a label specifying its literal or variable where appropriate, and a signed numerical coordinate. The third-list items determine the row type and are called anchors. An anchor is simply the third item of a triple. The table displays the intended coordinate inequalities when the labels agree. A key is an anchor of type $Y$ (clause test) or $K$ (node test). An ordinary deadline is the end $z=s+p_i$ of a short interval; a spare deadline is at $H_0$. A discard triple assigns a type-$F$ item to a deadline instead of a tree job. A credit is a type-$U$ or type-$V$ item of signed coordinate $-H_0$; zero-coordinate items of these types are not credits. The two signs share a limited supply of credits.

\begin{table}[htbp]
\centering
\begin{tabular}{cccll}
\toprule
First list & Second list & Third list & Purpose & Inequality\\
\midrule
\(X\)&\(U\)&\(Z\)&control&\(x-u\le a_j\)\\
\(X\)&\(W\)&\(Y\)&clause test&\(x+w\le q_j+p_i\)\\
\(X\)&\(D\)&\(K\)&node test&\(x+d\le q_j+p_i\)\\
\(S\)&\(D\)&\(A\)&tree job&\(s+d\le z\)\\
\(F\)&\(V\)&\(A\)&discard deadline&\(H_0-v\le z\)\\
\bottomrule
\end{tabular}
\caption{The five intended triple patterns. Here \(x\in\{a_j,q_j\}\) at a position, \(u,v\in\{0,H_0\}\), and \(d,w\) are resource values. The signed coordinate sum is the left-hand side minus the right-hand side.}
\label{tab:patterns}
\end{table}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.73cm,y=.75cm,font=\small,>=stealth]
\node[anchor=east] at (0,8.2){Control};
\draw[->,black!65] (1,8.2)--(12.5,8.2);
\foreach \x/\lab in {3/{x-u},6/{a_j},10/{x=q_j}}{\fill (\x,8.2) circle(1.7pt);\node[below=2pt] at (\x,8.2){$\lab$};}
\draw[->,blue,thick] (10,8.72)--node[above]{$-u$}(3,8.72);
\draw[densely dotted] (3,8.2)--(3,8.72) (10,8.2)--(10,8.72);
\node[anchor=east,align=right] at (0,5.75){Clause/node\\key};
\draw[->,black!65] (1,5.75)--(12.5,5.75);
\foreach \x/\lab in {2/{a_j},6/{q_j},10/{q_j+p_i}}{\fill (\x,5.75) circle(1.7pt);\node[below=2pt] at (\x,5.75){$\lab$};}
\draw[blue,thick] (2,7.0)--node[pos=.25,above]{$L_i$}(10,7.0);
\draw[teal,thick] (6,6.23)--node[above]{$p_i$}(10,6.23);
\draw[densely dotted] (2,5.75)--(2,7.0) (6,5.75)--(6,6.23) (10,5.75)--(10,7.0);
\node[anchor=east] at (0,3.3){Tree job};
\draw[->,black!65] (1,3.3)--(12.5,3.3);
\foreach \x/\lab in {2/{s},6/{z=s+p_i},10/{s+L_i}}{\fill (\x,3.3) circle(1.7pt);\node[below=2pt] at (\x,3.3){$\lab$};}
\draw[blue,thick] (2,4.55)--node[pos=.25,above]{$L_i$}(10,4.55);
\draw[teal,thick] (2,3.78)--node[above]{$p_i$}(6,3.78);
\draw[densely dotted] (2,3.3)--(2,4.55) (6,3.3)--(6,3.78) (10,3.3)--(10,4.55);
\node[anchor=east] at (0,.85){Discard};
\draw[->,black!65] (1,.85)--(12.5,.85);
\foreach \x/\lab in {2/{0},7/{z},10/{H_0}}{\fill (\x,.85) circle(1.7pt);\node[below=2pt] at (\x,.85){$\lab$};}
\draw[->,blue,thick] (10,1.37)--node[above]{$-v=-H_0$}(2,1.37);
\draw[densely dotted] (2,.85)--(2,1.37) (10,.85)--(10,1.37);
\end{tikzpicture}
\caption{Numerical tests (schematic, not to scale). In the control example a nonzero credit shifts $x=q_j$ to $x-u\le a_j$. The clause and node tests have the same equality $a_j+L_i=q_j+p_i$. For a tree job, the short duration $p_i$ fits its own ordinary deadline, while a long duration $L_i$ needs a later deadline. For a discard, a nonzero credit $v=H_0$ shifts the coordinate $H_0$ to zero, permitting an ordinary deadline $z$. A zero credit makes no shift in either test.}\label{fig:numerical-tests}\end{figure}

The items are generated by the following rules. The two signs of a variable share all duration items (type \(D\)) and both kinds of credits (types \(U,V\)). Items of type \(W\) are global. Every other item belongs to a particular literal.

\begin{enumerate}[label=\arabic*.]
\item At each present position \(j\) of each literal, supply \(h\) items of type \(X\) of coordinate \(a_j\) and \(h\) of coordinate \(q_j\). Supply \(h\) control anchors \(Z\) of coordinate \(-a_j\) and \(h\) anchors of type \(Y\) for a clause block or \(K\) for a node block, of coordinate \(-q_j-p_i\).
\item For each node of either tree at each variable of the formula, supply \(b_r\) durations \(D\) of value \(p_i\), and \(b_r\) of value \(L_i\). Recall \(b_r=hR_r\). These items are labeled by the variable, not its literal. For every slot of the node, supply an \(S\) item of value \(s\) and an ordinary \(A\) item of value \(-z\), labeled by the corresponding literal.
\item For every clause block supply \(2hR\) global items \(W\) of value \(p_i\) and \(hR\) of value \(L_i\). They have no literal or variable label.
\item At each literal add \(h\) spare \(A\) items of coordinate \(-H_0\) and \(h\) first-list items \(F\) of value \(H_0\). For each variable supply one \(U\) item per control anchor of its two signs and one \(V\) item per \(F\) of its two signs. Exactly \(h\) of each type per variable have coordinate \(-H_0\); all others have coordinate zero.
\end{enumerate}

Each of the three lists has length
\[
 B=6mhR+2N(3S_h+h).
\]
For clarity, we count the items of each type. There are $3mR$ clause--literal positions and $2NS_h/h$ node--literal positions: one node at depth $r$ has $R_r=b_r/h$ positions and $b_r$ slots, so one tree has $\sum_{r=0}^{h-1}R_r\prod_{i<r}b_i=S_h/h$ positions. There are $2NS_h$ slots and $2N$ literals. In the following inventory table, a clause block has $R$ positions at each of its three literals; the second column counts per clause block, the third per node--literal position, the fourth per slot, and the fifth per literal. Shared items are attributed to the position or slot generating them, not duplicated at both signs.
\begin{center}\small
\begin{tabular}{clrrrrl}\toprule
List&Type&Clause&Node pos.&Slot&Literal&Total\\\midrule
1&$X$&$6hR$&$2h$&0&0&$6mhR+4NS_h$\\
 & $S$&0&0&1&0&$2NS_h$\\
 & $F$&0&0&0&$h$&$2Nh$\\\midrule
2&$U$&$3hR$&$h$&0&0&$3mhR+2NS_h$\\
 & $W$&$3hR$&0&0&0&$3mhR$\\
 & $D$&0&0&2&0&$4NS_h$\\
 & $V$&0&0&0&$h$&$2Nh$\\\midrule
3&$Z$&$3hR$&$h$&0&0&$3mhR+2NS_h$\\
 & $Y$&$3hR$&0&0&0&$3mhR$\\
 & $K$&0&$h$&0&0&$2NS_h$\\
 & $A$&0&0&1&$h$&$2NS_h+2Nh$\\\bottomrule
\end{tabular}
\end{center}
Summing the last column separately for the three lists gives
\begin{align*}
 |\text{list 1}|&=(6mhR+4NS_h)+2NS_h+2Nh=B,\\
 |\text{list 2}|&=(3mhR+2NS_h)+3mhR+4NS_h+2Nh=B,\\
 |\text{list 3}|&=(3mhR+2NS_h)+3mhR+2NS_h+(2NS_h+2Nh)=B.
\end{align*}
In particular each literal generates equally many first items and anchors, and at each variable the number of duration, control and discard resources equals the number of non-clause anchors (these identities also hold after summing the two signs). The global $W$ items correspond to clause anchors, not to individual variables.

As an example of a position, if \(p_i=5,L_i=9,a_j=20\), then \(q_j=24\). The clause or node key has coordinate \(-29\); the first item of coordinate 24 can take a resource of 5 but not 9, whereas the first item of coordinate 20 can take either resource. This is the numerical test that will implement the clause condition.

\subsection{Encoding the labels and bounding incorrect matches}

In addition to its numerical coordinate \(w\), each item has an integer label score \(Q\). For variable \(i\), let \(b=16^i\); write \(\lambda=b\) on its positive literal and \(\lambda=4b\) on its negative literal. These quantities encode labels and are independent of the position values \(q_j\). Assign the following label scores:
\[
\begin{array}{c|rrr|rrrr|rrrr}
 \text{Type}&X&S&F&D&U&W&V&K&Z&Y&A\\\midrule
 Q&\lambda&\lambda&\lambda&b&b&0&b&-\lambda-b&-\lambda-b&-\lambda&-\lambda-b
\end{array}
\]
Let \(T_0=10(1+\max|w|)\), where the maximum is over all original items, and use signed numerical score \(T_0Q+w\) for matching. A table matching is legal if every triple uses one of Table~\ref{tab:patterns}'s five type patterns and has score sum nonpositive. We call a triple good if its literal-specific first item has the same literal as the anchor and its variable-specific second item (when present) belongs to that variable. At a good triple the sum of label scores is zero, so legality is exactly the corresponding coordinate inequality. For an arbitrary legal triple the integer sum of label scores must be nonpositive, since a positive sum contributes at least \(T_0>3\max|w|\).

Let \(d\) denote the deficiency of a table matching, i.e., \(B\) minus its number of triples. Each list has exactly \(d\) unused items. Call an item bad if it is unused or belongs to a triple that is not good. For a literal \(l\) let \(\beta_l\) be the number of its bad anchors. Assign charge three to each unused anchor of type \(K,Z,A\), charge two to each unused anchor of type \(Y\), and let \(E\) be the total charge of the unused anchors. Thus \(2d\le E\le3d\).

\begin{lemma}[Bounds on incorrect labels]\label{lem:errors}
For the opposite literals \(l,\bar l\) of any variable, \(\beta_l+\beta_{\bar l}\le E\). At any variable, at most \(3E\) duration items are bad.
\end{lemma}
\begin{proof}
Order the variables by their indices and the literals by variable, positive sign first. A legal triple cannot import a variable-specific item from a later variable: at such an anchor the absolute label capacity is at most \(5b\), and an item of a later variable has label score at least \(16b\). Nor can it import a first item from a later literal of the same variable, because the capacity at a positive-sign anchor is at most \(2b\), whereas the negative literal's first items have score \(4b\). All partner scores are nonnegative, so these comparisons alone rule out such imports.

For counting purposes let each first item contribute one variable unit and one literal unit, and let each second-list item except \(W\) contribute one variable unit. A \(Y\) anchor requires one variable unit and one literal unit, and every other anchor requires two variable units and one literal unit. These requirements sum to the charges just defined. At each literal the supply of literal units equals the number of its anchors, by the inventory. At each variable the supply of variable units equals the total requirement of its anchors. For every prefix of variables, all assigned anchors in the prefix consume variable units from that prefix. As its total initial supply equals its total demand, at most the missing variable requirements of anchors in that prefix can be supplied to anchors after the prefix. The same argument for any literal prefix bounds the outgoing literal units by the missing literal requirements of that prefix.

Fix a variable and let \(a\) be its number of unused anchors. A used but bad anchor either draws a partner from an earlier variable, or (if it is a negative anchor) draws the first item from the positive literal of this variable. The first kind is bounded by the missing variable requirements in the prefix strictly before the variable. The second is bounded by the missing literal requirements in the prefix ending at its positive literal. To see why these two bounds can be added, partition the charge of every unused anchor into variable units and literal units: three means $2+1$ for $K,Z,A$, and two means $1+1$ for $Y$. The first bound charges only variable units in the prefix strictly before the chosen variable. The second charges only literal units in the prefix ending at its positive literal. Even when the prefixes contain the same anchor, their units are disjoint. The unused anchors at the chosen variable are paid for using at least one of their own variable units, which were not used by either bound. The \(a\) unused anchors are bounded by their own missing variable requirements, disjoint from the missing variable requirements strictly before this variable. Their sum is at most \(E\). This proves the first assertion.

For a duration item of the variable, it is bad only if unused, used at a bad anchor of its own variable, or used at an anchor of a later variable (it cannot be used at an earlier one). There are at most \(d\) unused items of this type, at most \(E\) local bad anchors by the first assertion, and at most \(2d\) outgoing variable units by the prefix bound, since every unused anchor has at most two variable requirements. Hence there are at most \(3d+E\le(5/2)E\le3E\) bad durations.
\end{proof}

\section{Completeness and soundness of the numerical matching}\label{sec:matching}

\subsection{Completeness and an unconditional fractional solution}

We show that a satisfying assignment yields a perfect table matching with all triples good. In the following rules \(h\) identical items of each kind at a position may be indexed by \(1,\ldots,h\) to fix a particular pairing.

\paragraph{Controls.}
At a true literal, give all \(h\) long items \(q_j\) at each present position to the controls of the next present position. This is feasible because the next \(a_k\) is larger than \(q_j\). At the final present position, send its long items cyclically to the first position's controls using \(h\) nonzero \(U\) credits \(-H_0\), which make all these inequalities feasible. The remaining \(U\) items have zero coordinate. At a false literal, put the \(h\) short items \(a_j\) with their own controls and zero \(U\) items. Exactly one sign of every variable is true, so the common supply of \(U\) credits is used exactly.

\paragraph{Clause and node tests.}
The remaining items at a true literal are its short items for keys; at a false literal they are its long items. All keys use their own positions. A long item \(q_j\) can take the short resource \(p_i\); a short item \(a_j\) can take either resource because \(a_j+L_i=q_j+p_i\), as illustrated above. For a satisfied clause with \(t\ge1\) true literals, there are \((3-t)h\) long items per position. Assign them short resources; distribute the remaining short resources and all long resources to the short items. This consumes exactly the \(2h\) short and \(h\) long resources per position. At every node key, assign the long resource to true literals and the short resource to false literals. Each node therefore leaves \(b_r\) durations for its tree jobs, all short at a true literal and all long at a false literal.

\paragraph{Trees and discards.}
A true literal gives every start its own short duration and its own ordinary deadline. Its \(h\) discard items \(F\) get zero \(V\) items and the \(h\) spare deadlines \(H_0\); these are equalities. A false literal assigns the long duration of each slot to its own start. Remove its earliest \(h\) ordinary deadlines, using them for the \(h\) discard items with nonzero \(V\) credits. Insert its \(h\) spare deadlines for the tree jobs instead. Sorting the long completions and the remaining deadlines then gives a feasible assignment. Here is a proof of this last assertion. At any cut, the number of original ordinary deadlines on the left minus the number of long completions on the left counts exactly those slots with \(s+p_i\) on the left and \(s+L_i\) on the right. At most one such slot per depth exists, so the difference is at most \(h\). For a cut before the spare deadlines, removing the earliest \(h\) ordinary deadlines replaces their prefix count \(a\) by \(\max\{0,a-h\}\), which is at most the long-completion prefix count. After inserting the spare deadlines at \(H_0\), the same inequality holds since all long completions precede \(H_0\). Apply Lemma~\ref{lem:sorted} to the sorted long completions and remaining deadlines. Its hypothesis is precisely the prefix inequality just established, so matching in sorted order is legal. Exactly one sign of each variable uses the \(h\) nonzero \(V\) items, so that supply also balances.

This uses every item exactly once and every triple is good.

Even when the formula is not satisfiable, there is a perfect fractional table matching. Double all item counts and construct one true-mode and one false-mode matching at each literal, using each of the two opposite truth choices once at a variable. In a clause, at each position the six literal occurrences have exactly three long items, requiring \(3h\) short resources out of the \(4h\) available. Give the remaining short resources and all long resources to the three short-item batches. Thus all triples are feasible, despite possibly not corresponding to a single satisfying truth assignment. The common \(U,V,D\) inventories balance because both choices of each variable occur once. Assign the two copies of each item of every type, label and value to the corresponding uses, identify each copy with its original physical item, and give every used triple weight \(1/2\). Each original item is covered exactly once in total weight.

\subsection{Soundness}

We prove that a table matching of sufficiently small deficiency forces a satisfying assignment. The key parameter is \(E\), the charge of its unused anchors. Assume
\begin{equation}\label{eq:smallE}
 E\le h/(3+\tau).
\end{equation}
For a literal \(l\), let \(x_l\) count the nonzero \(U\) credits used in its good control triples, and let \(y_l\) count the nonzero \(V\) credits used in its good discard triples. For any two opposite signs, \(x_l+x_{\bar l}\le h\) and \(y_l+y_{\bar l}\le h\), because they share these stocks.

\begin{lemma}[A key needs a small resource]\label{lem:test}
At each present position \(j\) of literal \(l\), at least \(h-x_l-\beta_l\) good keys use long items of coordinate \(q_j\) from this position. Each such key uses a short resource of its own block or a resource of an earlier block.
\end{lemma}
\begin{proof}
No good key at position \(j\) can use a first item at a later position or a resource of a later block: each alone exceeds its right-hand side \(q_j+p_i\) and all relevant values are nonnegative. A good key taking a long item of this position can use a resource of value at most \(p_i\), so either the current short value or an earlier block's resource.

Let \(m'\) count the earlier positions present at this literal. Let \(\xi\) be the number of good keys at \(j\) taking items from those earlier positions. Let \(e_1,e_2,e_3\) be respectively the numbers of bad keys at earlier positions, bad controls at positions up to and including \(j\), and bad keys at \(j\). These sets of bad anchors are disjoint, so \(e_1+e_2+e_3\le \beta_l\).

The earlier positions supply \(2hm'\) first items. Their earlier good keys consume \(hm'-e_1\) of these items. Deduct also the \(\xi\) used by the current keys. At most \(hm'+e_1-\xi\) earlier first items are thus available for controls. There are \(h(m'+1)-e_2\) good controls up to \(j\), of which at most \(x_l\) use nonzero credits. Every other one needs an earlier first item or a short first item of the current position. Therefore at least
\[
 h(m'+1)-e_2-x_l-(hm'+e_1-\xi)
 =h-e_1-e_2-x_l+\xi
\]
of the \(h\) current short items are used by controls. If this lower bound is negative it is still valid. At most \(e_1+e_2+x_l-\xi\) short items of the current position can remain for its keys. The \(h-e_3\) current good keys use only earlier items, current short items or current long items. Subtracting the first two possibilities gives at least
\[
 h-e_3-\xi-(e_1+e_2+x_l-\xi)
 \ge h-x_l-\beta_l
\]
current long items. This proves both assertions.
\end{proof}

\begin{lemma}[A literal with few control credits needs tree credits]\label{lem:switch}
If \(h-x_l-\beta_l\ge\delta h\), then \(y_l\ge h-\beta_l\).
\end{lemma}
\begin{proof}
Suppose instead \(y_l<h-\beta_l\). Keep only the good tree jobs of literal \(l\) on ordinary deadlines (not spare deadlines). Each job gives an interval \([s,z]\) of length at least its assigned duration. At most \(\beta_l+y_l\) ordinary deadlines are missing from these jobs: a missing deadline is either a bad anchor or is used by a good discard, which can use an ordinary deadline only with a nonzero \(V\) credit because \(H_0>z\). The original short intervals of the tree are disjoint, and miss all leaves, by Lemma~\ref{lem:prefix}. At any cut the difference of the original start and ordinary-deadline prefix counts is thus at most one, and at a leaf it is zero. Removing starts can only decrease this difference; removing at most \(\beta_l+y_l\le h-1\) deadlines increases it by at most \(h-1\). The retained jobs therefore have overlap at most \(h\) at any cut and at most \(h-1\) at a leaf.

Fix a node \(i\) of this literal's tree, of depth \(r\) and slot length \(L_i\). Let \(\sigma_{>i}\) be the number of slots of nodes later in the \emph{combined} two-tree postorder at this variable. The two signs share their duration stock. The short value of the current node is strictly less than $L_i$, whereas every later node's short value exceeds $q_j+p_i>L_i$ for a position $j$ of this node, by the construction in Section~\ref{sec:reduction}. Earlier nodes have both resource values smaller than $L_i$. Each later node at depth $r'$ has $b_{r'}$ slots and exactly $2b_{r'}$ duration items. Therefore the exact count at this variable is
\[
 \#\{D\text{ items of value }\ge L_i\}=b_r+\sum_{i'\text{ later}}2b_{r(i')}=b_r+2\sigma_{>i}.
\]

Earlier good node keys cannot take these durations, because even the short resource of a later node exceeds their right-hand side. The current block has \(R_r\) positions. By Lemma~\ref{lem:test}, at least \(R_r\delta h\) of its \(b_r=hR_r\) keys take a smaller duration, and therefore at most \(b_r-R_r\delta h\) can use a duration at least \(L_i\). Later good node keys can take at most \(\sigma_{>i}\) of these items (one per key). At most \(3E\) duration items are bad, by Lemma~\ref{lem:errors}. Every remaining duration is in a good tree-job triple, from either sign. Among them at most \(2h\) jobs use spare deadlines, since there are \(h\) per sign. Subtracting all these possible uses from \(b_r+2\sigma_{>i}\) gives at least
\[
 b_r+2\sigma_{>i}-(b_r-R_r\delta h)-\sigma_{>i}-3E-2h
 =\sigma_{>i}+R_r\delta h-3E-2h
\]
good jobs of duration at least \(L_i\) on ordinary deadlines of the two signs.

If the other sign's tree is earlier, all its ordinary job intervals are shorter than \(L_i\), since its width is smaller. If it is later, its ordinary deadlines are all counted in \(\sigma_{>i}\). Within the current tree, every ordinary deadline strictly to the right of the current node's window also belongs to a later node: descendants lie in the window and earlier sibling subtrees precede it. Thus the total number of these jobs outside the current tree or ending to the right of the current window is at most \(\sigma_{>i}\). Now apply Lemma~\ref{lem:prefix} with overlap bound \(h\). At most \((h+1)U_r\) of the remaining jobs can start before the current window. Consequently at least
\begin{align*}
 R_r\delta h-3E-2h-(h+1)U_r
 &\ge 10h(1+U_r)-3E-2h-(h+1)U_r\\
 &> 0
\end{align*}
long jobs are entirely inside this node. The first inequality uses the choice \(R_r=A_0(1+U_r)\) and \(A_0\delta\ge10\); the strict inequality uses~\eqref{eq:smallE}, \(h\ge100\), and \(U_r\ge0\).

The selection property of Lemma~\ref{lem:descent} now holds at every internal node, independently of the earlier choices. Starting at the root, choose one such job in the current window and use Lemma~\ref{lem:geometry} to descend into a child window contained in its interval. Apply the same argument at the child. Each chosen job differs from all earlier ones, whose durations exceed the entire current window, by the width separation. After \(h\) steps all selected intervals contain the final leaf, strictly in their interiors (neither a slot start nor an ordinary deadline equals a leaf position). This contradicts the overlap bound \(h-1\) at a leaf. Therefore \(y_l\ge h-\beta_l\), as desired.
\end{proof}

\begin{lemma}[Recovering a satisfying assignment]\label{lem:soundness}
If a legal table matching satisfies~\eqref{eq:smallE}, the 3-SAT formula is satisfiable.
\end{lemma}
\begin{proof}
Opposite signs cannot both satisfy the premise of Lemma~\ref{lem:switch}: otherwise their tree credits would total at least \(2h-\beta_l-\beta_{\bar l}\ge2h-E>h\), contrary to their common supply. Declare a literal true if \(x_l+\beta_l>(1-\delta)h\), and false otherwise. At least one sign is true by the preceding argument. Two true signs would imply
\[
 2(1-\delta)h<x_l+x_{\bar l}+\beta_l+\beta_{\bar l}\le h+E,
\]
contradicting~\eqref{eq:smallE} and \(0<\delta<1/1000\). Thus exactly one sign of every variable is true.

For a false sign \(l\), its opposite has \(x_{\bar l}+\beta_{\bar l}>(1-\delta)h\). Because the two signs share the \(h\) control credits,
\[
 x_l+\beta_l\le h-x_{\bar l}+\beta_l
 <\delta h+\beta_l+\beta_{\bar l}\le\delta h+E.
\]
Assume that some clause has all three literals false. The clause's \(R=L_0N\) positions and Lemma~\ref{lem:test} then require at least \(3R((1-\delta)h-E)\) distinct short resources of its own block or resources of earlier blocks. There are precisely \(2Rh\) short resources in this block. All earlier clause keys were supplied with exactly as many global resources as their initial number of anchors; every earlier good key takes an earlier resource. The number of earlier resources not already consumed by these good keys is bounded by the number of earlier bad clause anchors. Summing Lemma~\ref{lem:errors} over the \(N\) variables bounds this number by \(NE\). Hence at most \(2Rh+NE\) such resources exist. But from~\eqref{eq:smallE} and~\eqref{eq:Lchoice},
\[
 3R((1-\delta)h-E)>2Rh+NE .
\]
This contradiction rules out an unsatisfied clause. The signs declared true give a satisfying assignment.
\end{proof}

\section{From numerical matching to exact-volume bin packing}\label{sec:exact}

The numerical matching constructed above uses triples of nonpositive score sum, not necessarily zero. To make the LP value equal to the total volume, we need full fractional bins. It is not sufficient to fill the slack of some individual matching: in a reduction, the filling items must be generated without knowing a satisfying assignment. We therefore first construct a fixed supply of positive numbers into which the slack of each triple of the integral or fractional plans can be decomposed. We call these numbers pieces of slack. They will be encoded as items in the second list.

\subsection{Decomposing the slack independently of the assignment}\label{sec:catalogue}

Recall that slack is minus the sum of the signed numerical coordinates (or scores when labels are present). In Section~\ref{sec:gap}, this is $-(s+\ell-e)=e-s-\ell$. For a good triple here the label scores cancel, so the same definition gives the right-hand side minus the left-hand side of Table~\ref{tab:patterns}. We use the two truth choices for each variable described in Section~\ref{sec:matching}, with fixed physical pairings within each variable for each choice, except for clause resources. Recall that the two sign trees may have different numerical resource values even though they have the same shape.

\paragraph{Controls.}
For each global position \(j\) define \(\Delta_j=q_j-a_j>0\). For \(j<J\), define \(g_j=a_{j+1}-q_j>0\), and set \(g_J=H_0+a_1-q_J>0\). These values describe gaps in the cyclically ordered positions, with period \(H_0\). A true literal sends its long items from a present position \(j\) to the next present control position \(k\) (using a credit on wrapping). The slack of this control triple equals \(a_k-q_j\) plus \(H_0\) if the jump wraps. Decompose it into the successive gaps \(g_j,g_{j+1},\ldots\) traversed and the internal widths \(\Delta_u\) of all strictly skipped positions. For a nonwrapping transition, the sum is
\[
 \sum_{u=j}^{k-1}g_u+\sum_{u=j+1}^{k-1}\Delta_u
 =a_k-q_j,
\]
by substituting \(g_u=a_{u+1}-q_u\) and \(\Delta_u=q_u-a_u\); wrapping adds \(H_0\) by the definition of \(g_J\). When a literal has only one present position, its transition returns to that position after a full turn. False controls are exact and contribute no pieces.

Each true sign at a variable makes \(h\) full turns, one per copy index, so every gap \(g_j\) has exactly \(Nh\) occurrences over all variables, independent of the chosen truth assignment. A skipped position is visited as a piece \(\Delta_j\) once per turn of a true sign at which it is absent.

\paragraph{Clause positions.}
In a clause with \(t\) true literals, the \(N\) true signs skip a given position in \((N-t)h\) turns. At the position, the long items of its \(3-t\) false signs consume \((3-t)h\) of the \(2h\) short resources. Thus \((t-1)h\) short items from true signs use short resources; each such triple has slack \(\Delta_j\), by \(a_j+L_i=q_j+p_i\). All other key triples are exact. Combining skipped-position pieces with these key pieces yields
\[
 (N-t)h+(t-1)h=(N-1)h
\]
copies of \(\Delta_j\) for every clause position. The argument also holds for the doubled plan: count in its two inventories before halving, giving twice this number. In particular no satisfying assignment is needed to specify the supply.

For a concrete count, take a single copy index ($h=1$ for illustration only) and $N=4$ variables. If a clause has $t=2$ true literals, two of the four true-sign turns skip its position. The one false literal takes one of the two short resources. Of the two true literals, one uses the remaining short resource, producing one more piece $\Delta_j$, and the other uses the long resource, producing no slack. Thus two skipped-position pieces plus one key piece give three copies of $\Delta_j$. If $t=1$, the three skipped-position pieces already give three copies, and if $t=3$, one skipped-position piece plus two key pieces give three. At a node position the true key instead always uses the long resource, and the false key always uses the short resource; both have zero slack. The skipped positions of the false tree contribute the compensating pieces in the following calculation.

\paragraph{Node positions and the two different trees.}
At a node, both key modes are exact: a true sign uses the short first item and the long resource, and a false sign uses the long first item and the short resource. At each variable, the true tree uses short jobs and discards spare deadlines with zero credits, all exact. The false tree uses long jobs and discards the earliest \(h\) ordinary deadlines with nonzero credits. Compare that plan to the all-short plan on the same tree. The first items and deadlines are identical as multisets, so their total contributions to the slack do not change; the \(h\) nonzero credits increase the total slack by \(hH_0\), and the increased duration of each slot decreases it by \(L_i-p_i\) at its node. Thus the sum of job and discard slacks of the false tree is
\begin{equation}\label{eq:false_slack}
 hH_0-\sum_{i\text{ in false tree}} b_{r(i)}(L_i-p_i).
\end{equation}
All individual slacks in the selected false plan are nonnegative by the sorted matching argument. In the control turns of the true sign of this variable, exactly the node positions of the false sign are skipped. The sum of pieces \(\Delta_j\) at these skipped node positions, with multiplicity \(h\), is
\[
 \sum_{i\text{ in false tree}} hR_{r(i)}(L_i-p_i)
 =\sum_{i\text{ in false tree}} b_{r(i)}(L_i-p_i).
\]
Adding this to~\eqref{eq:false_slack} gives \(hH_0\), independent of the sign choice. The individual pieces can differ between the choices. We next make their multiset identical.

For each variable separately, compute the two lists of positive pieces consisting of the false-tree job and discard slacks (omit zeros) and the skipped-node-position pieces, one list for each truth choice. Both sum to \(hH_0\). Place each list consecutively on the interval \([0,hH_0]\) in any fixed order. Cut this interval at the union of the two sets of cumulative sums. Each elementary subinterval now lies inside exactly one original piece of each list, so splitting the original pieces at these cuts yields the same multiset of lengths in both lists. Supply one item (token) for the length of each elementary subinterval, separately for this variable. In either plan exactly one of its two candidate occurrences uses this token; in the doubled plan both occurrences are used once. Dividing by two gives total usage one. The number of subintervals is at most the sum of the lengths of the two lists (where length means the number of pieces).

For example, if the two lists of slacks and skipped-position pieces were \((3,4)\) and \((2,5)\), their common total would be seven. The cuts at 0, 2, 3 and 7 give the common pieces 2, 1 and 4. In the first plan the slack of three is split into 2 and 1; in the second plan the slack of five is split into 1 and 4.

\paragraph{Generating a catalogue.}
A catalogue specifies potential triple uses and their prescribed sequences of positive slack pieces, with an empty sequence for exact triples. Generate the catalogue for both local truth choices at each variable, for every control, node key, tree job and discard occurrence. For a clause position and each copy index, list the candidate pairings by numerical resource value: a long item with a short resource and a short item with either resource. For a fixed value use one chain, regardless of the identity of the interchangeable physical resource; actual physical resource choices are made only in the final triple of this chain. Each candidate is given its own chain of states in the next subsection. Index identical copies of items consistently, using the same index along each control turn. We will need only a constant number of candidate choices at any clause position and index. In the doubled plan every sign occurs once in each mode, so none of these candidates needs to be selected twice per original copy index.

Let \(P_0\) be the total number of positive piece occurrences in all the catalogue chains, counted with their multiplicities (including candidate choices that are not eventually selected). The total number of pieces along one control turn before the node-piece refinement is at most \(2J\). For a single variable the number of additional cuts introduced by its common refinement is at most the combined number of original tree/discard/skipped-node pieces across the two choices, which is \(O(S_h+h)\). There are \(O(NhJ)\) initial control pieces, \(O(NS_h+Nh)\) tree pieces, and \(O(mhR)\) clause-key pieces. Since \(J=mR+2S_h/h\), we obtain
\begin{equation}\label{eq:sizeP}
 P_0=O(NhmR+NS_h+Nh).
\end{equation}
All constants here are independent of \(N,h\). The catalogue and token supply are computed using just these local rules for the two choices of each variable.

\subsection{Using the pieces to obtain full triples}

Keep the original three lists with their signed numerical scores. A catalogue chain begins at a first-list item of type \(I\in\{X,S,F\}\) and score \(u_0\). Let \(v_1,\ldots,v_a>0\) be its sequence of slack pieces, so \(\sum_{j=1}^a v_j\) is the original triple's slack. Define \(u_i=u_0+\sum_{j=1}^i v_j\) for \(1\le i\le a\). For each \(i\), create one first-list state item of the same type \(I\) and score \(u_i\), and its paired third-list state anchor of new type \(H_I\) and score \(-u_i\). Distinct occurrences have distinct physical states even if their scores coincide.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,>=stealth]
\node[draw] (u0) at (0,0){$u_0$};\node[draw] (u1) at (2.6,0){$u_1$};\node[draw] (u2) at (5.2,0){$u_2$};\node[draw] (ua) at (8,0){$u_a$};
\draw[->] (u0)--node[above]{$v_1$}(u1);\draw[->] (u1)--node[above]{$v_2$}(u2);\draw[->,dashed] (u2)--node[above]{$\cdots,v_a$}(ua);
\foreach \i in {1,2,a}{\node[draw] (n\i) at (u\i |- 0,-1.1){$-u_\i$};\draw[dashed] (u\i)--(n\i);}
\node[align=center] at (4,-2){Selected: consecutive transition equalities.\\Unselected: each pair $(u_i,-u_i)$ uses a zero token.};
\end{tikzpicture}
\caption{A chain of states absorbs precisely the original triple's slack $\sum_{i=1}^{a}v_i$. The original first item is sent to the chain and the final state is sent to the original resource and anchor.}\end{figure}

In the second list add the fixed supply of positive tokens established above (type \(T'\)) and enough zero tokens of this type to obtain exactly \(P_0\) new items in the second list. The total number of positive tokens cannot exceed \(P_0\): the unconditional fractional plan uses these pieces with total weight one on each token, and only the catalogue states can use them, with weight at most one per state. One can equivalently count the fixed supply from the piece groups and note that each group has no more active occurrences than candidates. The new lists have equal length \(K'=B+P_0\).

A selected original triple is represented by the equality triples \((u_{i-1},v_i,-u_i)\), \(1\le i\le a\), and a last triple consisting of \(u_a\), its original resource and its original anchor. The last score sum is zero because \(u_a-u_0\) equals the slack of the original triple. For an unselected chain, each state uses its own equality triple \((u_i,0,-u_i)\) with a zero token. In a fractional plan use the selected chain at the weight of the original triple and its state loops at the complementary weight. The incoming and outgoing uses of every state therefore sum to one on both its items. Original first items, resources and anchors have total coverage one by the numerical plan, and the positive tokens have total usage one by their construction. The remaining zero-token usage is exactly \(P_0\) minus the number of positive tokens, since every state anchor is used with total weight one in a token triple. Distribute this usage over zero tokens of identical score; for an integral plan use each physical zero token once. This proves that the new lists admit a perfect matching of equalities when the formula is satisfiable, and always admit a perfect fractional matching of equalities.

\subsection{First numerical encoding as bin sizes and recovery}

For each of the fifteen types assign the integer weight \(w\), tie value \(\vartheta\), charge \(\kappa\), and auxiliary price \(\pi\) in Table~\ref{tab:code}. The charges of original anchors agree with their charge in the numerical matching; the state anchors each receive charge three. All other items receive zero charge. We use \(\pi\) only in the analysis, not to define the instance.

\begin{table}[htbp]
\centering\small
\begin{tabular}{c|rrr|rrrrr|rrrrrrr}
&X&S&F&D&V&T'&U&W&K&A&$H_X$&$H_S$&$H_F$&Z&Y\\\midrule
w&20&17&18&8&7&19&12&11&13&16&2&5&4&9&10\\
$\vartheta$&-10&0&-1&0&1&-11&8&6&10&0&21&11&12&2&4\\
$\kappa$&0&0&0&0&0&0&0&0&3&3&3&3&3&3&2\\
$\pi$&58&49&52&24&21&55&34&31&34&43&3&12&9&24&27
\end{tabular}
\caption{Weights, tie values, charges and prices for the first encoding. The three column groups correspond to the three lists.}
\label{tab:code}
\end{table}

Give an item of score \(u\) and type values \(w,\vartheta\) size
\[
 \frac13+\eta\bigl(100(3w-41)+\vartheta+\rho u\bigr),
\]
where \(\rho>0\) is rational with \(|\rho u|<1/10\) for all items and \(\eta>0\) is rational and sufficiently small for the size restriction of Theorem~\ref{thm:hard}. Since every size exceeds \(1/4\), each bin has at most three items. Two items have weight at most 40, and any triple of weight greater than 41 exceeds capacity (the sum of the leading terms is at least 300 and the other terms are strictly smaller in absolute value). Precisely the eight triples consisting of the five table patterns and the three state patterns \((I,T',H_I)\) have total weight 41 and tie sum zero. Every other triple of weight 41 has positive tie sum. For example, \(X,U,Z\) has weights \(20+12+9=41\) and tie values \(-10+8+2=0\). All eight patterns fit precisely when their numerical score sum is nonpositive, and are full at equality.

These finite arithmetic claims can be checked directly from Table~\ref{tab:code}: number its columns from 1 to 15 and, for each first index \(i=1,\ldots,15\), each second index \(j=i,\ldots,15\), and each third index \(k=j,\ldots,15\), add the corresponding three entries in each row. This enumerates all \(\binom{17}{3}=680\) possible unordered type triples, including repeated types. Of these, 21 have weight 41; eight have tie sum zero (the eight patterns just listed), and the other 13 have tie sum at least one. Each of the eight patterns has price sum 116. The maximum sum of prices and charges over triples of weight at most 40 is 116, and the maximum single-item price plus charge is 58. These last two checks will be used in Lemma~\ref{lem:charge}. Therefore every feasible weight-41 bin is one of the specified patterns, and the integral and fractional equality plans give full bins. Their perfect fractional coverage proves that the total volume and both LP values are \(K'\).

\begin{lemma}[Recovering a table matching]\label{lem:trace}
Suppose some disjoint feasible weight-41 bins of this instance are given. One can recover a legal table matching whose total charge \(E\) of unused original anchors is at most the total charge of all original and state anchors outside these bins.
\end{lemma}
\begin{proof}
Consider an original anchor in one of these bins. Its bin uses an original resource and a first item of the required type. This first item may be original or may be a state. In the latter case, look for the paired state anchor in the given bins. If it is absent, abandon this original triple. Otherwise its bin uses the same first type and a token of nonnegative value, so the first coordinate in this preceding triple is at most the coordinate of the state item whose paired anchor we followed. Continue until an original first item is reached or a missing state anchor is encountered.

The backwards traces starting from different original anchors are disjoint: every first item occurs in at most one bin, and each state item has exactly one paired anchor. More explicitly, form directed arcs from a first item used in a recognized token triple to the state item paired with that triple's anchor. Each first item has at most one outgoing arc; each state item has at most one incoming arc. The first item in an original-anchor bin has no outgoing arc. Every vertex on a directed cycle already has its unique outgoing arc on that cycle. If a backwards trace from an original-anchor bin reached a vertex of a cycle, following the arcs forward from that vertex would stay on the cycle, but would also have to reach the original-anchor first item, which has no outgoing arc and therefore cannot be on a cycle. This is impossible. Likewise, if two traces met at a vertex, following its unique outgoing arcs would reach both distinct original-anchor first items, which is impossible. Finiteness of the inventory proves the stated termination alternatives.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth,font=\small]
\node[draw] (orig) at (0,0){Original item};\node[draw] (st1) at (3,0){State $u_1$};\node[draw] (st2) at (6,0){State $u_2$};\node[align=center] at (9,0){Original\\anchor bin};
\draw[->] (orig)--node[above]{token bin}(st1);\draw[->] (st1)--node[above]{token bin}(st2);\draw[->,dashed] (st2)--(8.2,0);
\draw[<- ,blue,thick] (0,-.7)--node[below]{backwards trace}(6,-.7);
\node[align=center] at (4.5,-1.6){Stop successfully at an original item;\\stop unsuccessfully if the required paired anchor is absent.};
\end{tikzpicture}
\caption{Recovery follows the token-bin arcs backwards, beginning with the first item of an original-anchor bin. Dashed attachment on the right is not a token-bin arc. Each arc has a unique predecessor and successor at its endpoints, so different traces cannot merge.}\end{figure}

On success, replace the original-anchor bin's first item by the original item at the end of the backwards trace, keeping its resource and anchor. The type is unchanged and the coordinate has not increased, so the table inequality remains legal. Different successes use distinct original first items, distinct original resources and distinct original anchors. Thus they form a table matching. An original anchor is unused either because it was outside the given bins, or because its trace met a missing state anchor. These charges are paid by disjoint missing anchors; the maximum charge of an original anchor is three and each state anchor has charge three. This proves the claimed bound.
\end{proof}

\begin{lemma}[Charge bound for extra bins]\label{lem:charge}
From a packing in \(K'+c\) bins, we can recover a legal table matching with \(E\le116c\).
\end{lemma}
\begin{proof}
Use all weight-41 bins for Lemma~\ref{lem:trace}. On each such bin, the three prices \(\pi\) in Table~\ref{tab:code} sum to 116. The perfect fractional packing consists of these patterns and covers every item with weight one, so the sum of all item prices is \(116K'\). On every other feasible bin the sum of prices plus the sum of charges is at most 116: this holds for a triple of weight at most 40 by the finite enumeration immediately following Table~\ref{tab:code}, and for at most two items because each \(\pi+\kappa\le58\). Let $b$ count weight-41 bins and $Q_{\mathrm{out}}$ denote the charge of items in all other bins. Every non-anchor has charge zero. The total price in the other bins equals $116K'-116b$, because the weight-41 bins have price sum $116b$. Summing price plus charge only over the other $K'+c-b$ bins gives
\[
 (116K'-116b)+Q_{\mathrm{out}}\le116(K'+c-b).
\]
Subtracting $116K'-116b$ from both sides gives the desired bound.
Thus \(Q_{\mathrm{out}}\le116c\), which bounds \(E\) by Lemma~\ref{lem:trace}.
\end{proof}

\subsection{Height calibration and hardness}

We now choose the height and verify the polynomial size of the reduction. Fix an integer $a_0\ge6$, treated as a constant. This convenient lower bound ensures that the clause term $NhmR=O(N^5h)$ in~\eqref{eq:sizeP} is dominated by $N^{a_0+1}$. For sufficiently large \(N\), take the largest integer \(h\) for which \(S_h\le N^{a_0}\). The branching recurrence gives \(b_0=A_0h\) and \(b_{r+1}=(1+A_0h)b_r\). Therefore
\[
 \log S_h=\tfrac12 h^2\log h+O(h^2),\qquad
 h=(2\sqrt{a_0}+o(1))\F(N).
\]
For the first equality, the last summand of \(S_h\) equals \((A_0h)^h(1+A_0h)^{h(h-1)/2}\), and it bounds the sum up to a factor \(h\). For the second, maximality gives \(S_h\le N^{a_0}<S_{h+1}\); applying the first estimate at both heights yields \(a_0\log N\sim h^2\log h/2\). Taking logarithms gives \(\log h\sim(\log\log N)/2\), and substitution proves the formula. The height can be found by integer calculations of the branching factors and their products, stopping when the bound is exceeded.

The number \(n=3K'\) of constructed items satisfies \(n=O(N^{a_0+1})\): indeed \(B=O(mhR+NS_h+Nh)\) and~\eqref{eq:sizeP} bounds the number of states; \(m=O(N^3)\), \(R=O(N)\), and \(h=O(\F(N))\). All numerical values have polynomial bit length as well. The integer maximum is updated polynomially many times, each update increasing its magnitude by at most a polynomial factor in the number of slots and positions (this follows directly from the formulas for \(L_i\), widths and the \(a_j,q_j\)). The labels \(16^i\) have \(O(N)\) bits, and the score multiplier and all piece sizes and states are computed using sums, differences and products of these values and polynomially many counts. The common refinements use integer cuts. The final rational rescaling can be specified using the maximum absolute score and maximum weight term with polynomial bit length. In particular the algorithm never enumerates the integers between two coordinates.

If the formula is satisfiable, the integral equality plan packs the items in \(K'=n/3\) bins. Otherwise Lemma~\ref{lem:soundness} forces every table matching to have \(E>h/(3+\tau)\). Lemma~\ref{lem:charge} implies
\[
 \OPT(I)-n/3>\frac{h}{(3+\tau)116}
 \ge\left(\frac{2\sqrt{a_0/(a_0+1)}}{(3+\tau)116}-o(1)\right)\F(n),
\]
where \(\F(n)\le(\sqrt{a_0+1}+o(1))\F(N)\) follows from \(n=O(N^{a_0+1})\) and monotonicity of \(\F\) for sufficiently large arguments. For any fixed \(\gamma<1/174=2/(3\cdot116)\), choose the rational \(\tau\) sufficiently small and the integer \(a_0\) sufficiently large that the coefficient preceding the \(o(1)\) term is greater than \(\gamma\). These constants are fixed before the reduction. Padding the input with a fixed number of unused variables if necessary handles small \(N\). The reduction distinguishes the cases of Theorem~\ref{thm:hard}; an integer decision threshold is \(n/3+\lfloor h/((3+\tau)116)\rfloor\), which is computable without evaluating logarithms. This proves the hardness theorem without the distinct-size requirement.

\section{Hardness with distinct sizes}\label{sec:distincthard}

We need one more transformation for the distinct-size part of Theorem~\ref{thm:hard}. Simply perturbing item sizes independently would destroy the full fractional bins. Instead we construct an auxiliary inventory of distinct items allowing each candidate equality triple to be selected or not selected, while preserving all exact equalities. We give the transformation as a lemma and then apply it to a linear-size catalogue of our reduction.

\begin{lemma}[Removing size repetitions]\label{lem:distinct}
Let an instance have three lists of \(k\) items each, all rational sizes in \((1/4,1/2)\). Suppose a catalogue of \(m_0\) full transversal triples (one physical item from each list) supports a perfect fractional matching. In polynomial time one can form an instance of \(n'=9k+27m_0\) distinct rational sizes arbitrarily close to \(1/3\), all in \((1/4,1/2)\), with total size and both LP values \(k'=n'/3\), satisfying:
\begin{enumerate}[label=(\roman*)]
\item A perfect integral matching from the catalogue implies a packing in \(k'\) bins.
\item A packing in \(k'+c\) bins permits the recovery of at least \(k-70c\) disjoint feasible transversal triples of the original instance, not necessarily belonging to the catalogue.
\end{enumerate}
\end{lemma}
\begin{proof}
Multiply the deviations of all original sizes from \(1/3\) by a positive common denominator, obtaining integers \(v_a\) for original physical items \(a\). Every catalogue triple has value sum zero. A triple of original items fits if and only if its value sum is at most zero.

\paragraph{Step 1: roles and their scores.}
Each new item has a role specifying which of the intended triple patterns it belongs to. There are three main roles \(P_i\) for the original list index \(i=1,2,3\), four token roles \(A_1,B_1,C_1,D_1\), and six state-anchor roles. In this lemma alone we abbreviate the four token roles as \(A,B,C,D\); they are unrelated to the types of the earlier reduction. The permitted token roles for three successive steps at position \(i\) are
\[
 (L_{ij})=\begin{pmatrix} B&A&A\\ B&B&D\\ B&C&C\end{pmatrix}\quad(1\le i,j\le3).
\]
For each permitted pair \((i,L)\), let \(H_{iL}\) denote its anchor role. Assign role score \(p\) and charge \(q\) according to
\[
\begin{array}{c|rrr|rrrr|rrrrrr}
 &P_1&P_2&P_3&A&B&C&D&H_{1A}&H_{1B}&H_{2B}&H_{2D}&H_{3C}&H_{3B}\\\midrule
 p&-5&31&-26&-14&28&-7&14&19&-23&-59&-45&33&\,-2\\
 q&1&1&1&0&0&0&0&2&2&2&2&2&2
\end{array}
\]
By direct inspection, each \(p+q\le35\), and every triple of negative score sum satisfies \(\sum(p+q)\le0\). To verify the latter inequality, enumerate all triples of column indices \(1\le i\le j\le k\le13\), add their scores, and for negative sums take the maximum sum of scores plus charges. Of the \(\binom{15}{3}=455\) triples, 256 have negative score sum, and this maximum is zero. There are nine triples with score sum zero, exactly
\[
 (P_1,P_2,P_3),\quad(A,A,B),\quad(C,C,D),\quad
 (P_i,L,H_{iL})\ \text{for the six permitted pairs}.
\]
We call these respectively main triples, correction triples, and transition triples.

\paragraph{Step 2: inventory associated with original items and candidate triples.}
In addition to its role, each item has a rational coordinate consisting of an integral base and a small perturbation. For each original item \(a\) in column \(i\), choose small rational parameters \(\delta_a,\alpha_a,\beta_a\) satisfying \(\delta_a+\alpha_a+\beta_a=0\). Supply a main item of role \(P_i\) and coordinate \(v_a+\delta_a\) and two tokens of roles \(L_{i2},L_{i3}\) and coordinates \(\alpha_a,\beta_a\). These tokens have base zero. This supplies three new items per original item, hence \(9k\) items.

For every catalogue triple \((a_1,a_2,a_3)\) independently, introduce nine local tokens of roles \(L_{ij}\) and coordinates \(z_{ij}\), subject to
\[
 z_{12}+z_{22}+z_{13}=0,\qquad z_{32}+z_{23}+z_{33}=0.
\]
For each \(i\) define, using cyclic indexing on \(i+1\),
\begin{align*}
 u_{i0}&=v_{a_i}+\delta_{a_i},&
 b_{i1}&=z_{i+1,1},& b_{i2}&=\alpha_{a_i},& b_{i3}&=\beta_{a_i},\\
 u_{ij}&=u_{i,j-1}+b_{ij}-z_{ij} &&(1\le j\le3).
\end{align*}
Supply three new main items of role \(P_i\) and coordinates \(u_{ij}\), and three state anchors of roles \(H_{i,L_{ij}}\) and coordinates \(-u_{ij}-z_{ij}\), for \(j=1,2,3\). Their bases are respectively \(v_{a_i}\) and \(-v_{a_i}\). Together with the nine local tokens this adds 27 items for the catalogue triple.

\paragraph{Step 3: proof of completeness and fractional feasibility.}
The inventory associated with one catalogue triple has two ways to be packed. If the triple is inactive, use its nine transition triples
\[
 (u_{ij},z_{ij},-u_{ij}-z_{ij})\qquad(1\le i,j\le3).
\]
Each is an equality and uses its own main item, local token and anchor. If it is active, use the nine transition triples
\[
 (u_{i,j-1},b_{ij},-u_{ij}-z_{ij})\qquad(1\le i,j\le3).
\]
Each is again an equality by the recurrence. Figure~\ref{fig:distinct-gadget} shows the active chains in all three columns and how the tokens are distributed. In each transition the incoming main item and the token are packed with the state anchor indicated in the caption; the outgoing main item is a different physical item and remains available for the next transition. The first steps use the three local tokens of role \(B\) from the first positions by a cyclic permutation. The next steps take both private tokens of each original item. In this case the six remaining local tokens form the two correction triples by the defining equations on the \(z_{ij}\)'s. The final main items \(u_{13},u_{23},u_{33}\) form a main triple of sum zero: summing the recurrence and using the private perturbation equation, we have
\[
 u_{i3}=v_{a_i}+z_{i+1,1}-z_{i1}-z_{i2}-z_{i3}.
\]
The original values sum to zero, the cyclic terms cancel, and the remaining six \(z\)'s sum to zero by the two correction equations.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
 main/.style={draw,rounded corners=2pt,minimum width=1.35cm,minimum height=.56cm,inner sep=3pt},
 tok/.style={font=\small,align=center}]
\node[anchor=west,font=\small\bfseries] at (0,1.0){Active catalogue triple};
\foreach \i/\y/\cyc/\rA/\rB in {1/0/2/A/A,2/-1.1/3/B/D,3/-2.2/1/C/C}{
 \node[anchor=east] at (.0,\y){$P_\i$};
 \node[main,fill=black!6] (u\i0) at (1,\y){$u_{\i0}$};
 \node[main] (u\i1) at (4.0,\y){$u_{\i1}$};
 \node[main] (u\i2) at (7.0,\y){$u_{\i2}$};
 \node[main,fill=teal!11] (u\i3) at (10.0,\y){$u_{\i3}$};
 \draw[->,blue,thick] (u\i0)--node[tok,above]{$z_{\cyc1}$ ($B$)} (u\i1);
 \draw[->,thick] (u\i1)--node[tok,above]{$\alpha_{a_\i}$ ($\rA$)} (u\i2);
 \draw[->,thick] (u\i2)--node[tok,above]{$\beta_{a_\i}$ ($\rB$)} (u\i3);
}
\node[align=center,draw,rounded corners=2pt,fill=teal!11,inner sep=5pt] at (12.2,-1.1){Main triple\\$(P_1,P_2,P_3)$};
\foreach \i in {1,2,3}{\draw[teal!70!black,->] (u\i3.east)--(11.15,-1.1);}
\node[anchor=west] at (0,-3.05){\textbf{Remaining six local tokens:} two correction triples};
\node[draw,rounded corners=2pt,align=center,inner sep=5pt] at (3.15,-3.93){$(z_{12},z_{13},z_{22})$\\roles $(A,A,B)$};
\node[draw,rounded corners=2pt,align=center,inner sep=5pt] at (8.85,-3.93){$(z_{32},z_{33},z_{23})$\\roles $(C,C,D)$};
\node[anchor=west,font=\small\bfseries] at (0,-4.88){Inactive catalogue triple};
\node[main] (one) at (1.35,-5.58){$u_{ij}$};
\node[main] (two) at (4.25,-5.58){$z_{ij}$};
\node[main] (three) at (7.8,-5.58){$-u_{ij}-z_{ij}$};
\draw[black!65] (one)--(two)--(three);
\node[anchor=west,align=left] at (9.1,-5.58){one bin for each\\$i,j\in\{1,2,3\}$};
\end{tikzpicture}
\caption{The construction of Lemma~\ref{lem:distinct}. In the active case, each arrow in row $i$ and step $j$ denotes the transition bin $(u_{i,j-1},b_{ij},-u_{ij}-z_{ij})$; the arrow label is the token coordinate and its role. The three $B$-tokens $z_{11},z_{21},z_{31}$ are used cyclically, and the next two arrows use the original item's private tokens. The three terminal main items form one main triple, while the six remaining local tokens form the two indicated correction triples. In the inactive case each of the nine local states, tokens and anchors is packed in its own transition bin, without using any original item or private token.}\label{fig:distinct-gadget}
\end{figure}

For a perfect integral catalogue matching activate its selected triples and deactivate all others. Every original main item and its two private tokens is used once, as is every local item. For a perfect fractional matching, use each active plan with the weight of the catalogue triple and its inactive plan with the complementary weight. Each local item has total weight one and each original item and its two private tokens have total weight one. Thus both plans use only equality triples of prescribed roles.

\paragraph{Step 4: distinct coordinates.}
Choose the independent rational perturbations small enough that the absolute perturbation from the integer base of every item is less than \(1/10\). Within a role, any two items have different affine coordinate forms in the independent variables. For tokens this follows by using two independent parameters per private triple of perturbations and two independent values out of the three in each correction equation; each dependent value is minus the sum of the other two. The local \(z_{i1}\)'s are all independent. Each newly generated main item contains the private difference \(z_{i+1,1}-z_{i1}\) of its own candidate triple, unlike an original main item or an item from another candidate. Within a chain the coordinate differences are \(\alpha_{a_i}-z_{i2}\), \(\beta_{a_i}-z_{i3}\), or their sum. None is identically zero because the private perturbations are independent of the local ones. For anchors within a role, the term \(-z_{i+1,1}\) distinguishes anchors from different candidate triples. Within one chain, the first anchor differs from both later anchors by the latter's additional occurrence of \(z_{i1}\). The last two anchors differ, up to sign, by \(z_{i2}-\beta_{a_i}\), a nonzero affine form. Original main items themselves have independent private perturbations. Hence no same-role equality is forced.

For a polynomial-bit implementation, eliminate dependent parameters using the zero-sum equations. All unintended same-role equalities are nonzero affine forms by the preceding argument. Take a rational open box around the origin sufficiently small that every individual perturbation has absolute value below $1/10$ (for example, bound the absolute coefficient sum of each perturbation and choose each independent parameter smaller than $1/(20(1+C))$, where $C$ is the largest such sum). Apply Lemma~\ref{lem:generic} to the polynomially many pairwise comparisons. This guarantees distinctness, the perturbation bound and polynomial encoding length.

\paragraph{Step 5: sizes and recovery.}
With role score \(p\) and coordinate \(u\) use size \(1/3+\eta(p+\rho u)\), with rational \(\rho,\eta>0\), \(|\rho u|<1/10\), and \(\eta\) sufficiently small. The distinct role scores separate the roles, and distinct coordinates separate items within a role. All sizes meet the required interval. Step 3 gives the desired full plans and proves the volume and both LP assertions.

Assign each item weight \(70+p\). The perfect fractional plan has triples of weight 210 and covers the inventory, so the total weight is \(210k'\). Call a bin recognized if it is a triple of role-score sum zero. Every other feasible bin has weight plus total charge at most 210. For triples this follows because positive role-score sums cannot fit (scores are integral and three scaled coordinates have absolute sum less than \(3/10\)); for negative role-score sums use the checked inequality \(\sum(p+q)\le0\). Pairs and singletons satisfy the bound since \(70+p+q\le105\). Summing over the bins of a packing in \(k'+c\) bins and subtracting the total weight gives at most \(210c\) charge outside recognized bins.

Every recognized bin also has coordinate sum nonpositive. As each of its three coordinates differs from its integer base by less than \(1/10\), its base sum is nonpositive as well. Let \(B_P\) be the number of main items and \(B_H\) the number of state anchors outside recognized bins; their total charge is \(B_P+2B_H\le210c\). If \(b\) recognized main triples occur, then
\[
 3k-3b=B_P-B_H.
\]
Indeed the inventory has \(3k\) more main items than state anchors; among recognized bins, each transition has one main item and one anchor, correction triples have neither, and each main triple contains three main items. Subtract the counts inside recognized bins from the counts in the inventory to obtain the identity.

From each item of every recognized main triple, follow the backwards trace of paired anchors and their transition triples, as in Lemma~\ref{lem:trace}. At a transition the first item has the same column role as the state item whose paired anchor we followed. Since the token has base zero, the base of the preceding main item is at most that of the followed state. Traces are disjoint, cannot enter a directed cycle, and end at an original main item or a missing state anchor, by precisely the arc argument in Lemma~\ref{lem:trace}. Each failed main triple can be charged to a different missing state anchor. Thus at least \(b-B_H\) main triples have three successful traces. Project them to their original items; they are transversal, disjoint, and their base sums are nonpositive because none of the bases increased during the traces. Consequently the number of missing triples is at most
\[
 k-b+B_H=(B_P+2B_H)/3\le70c.
\]
This proves (ii), and (i) was established in Step 3. All inventories, equations and rescalings have polynomial encoding length and can be generated in polynomial time.
\end{proof}

\subsection{Application to the hardness construction}

Use the numerical lists of Section~\ref{sec:exact}, including all state items and tokens, but change the encoding before applying Lemma~\ref{lem:distinct}. We require only transversal triples at this intermediate stage. Use types and charges $\kappa$ as in Table~\ref{tab:code} and the new integer scores \(p'\) and auxiliary prices \(b'\) below:
\[
\begin{array}{c|rrr|rrrrr|rrrrrrr}
&X&S&F&D&V&T'&U&W&K&A&H_X&H_S&H_F&Z&Y\\\midrule
p'&0&-2&-5&-4&-1&0&-7&-8&4&6&0&2&5&7&8\\
b'&0&-6&-14&14&22&25&5&2&-14&-8&-25&-19&-11&-5&-2
\end{array}
\]
Give an item of coordinate \(u\) size \(1/3+\eta(p'+\rho u)\) with the usual small positive rational scales. Among transversal triples the eight intended type patterns are exactly those with sum of \(p'\) equal to zero; these triples fit precisely when their coordinate sum is nonpositive. On them the sum of \(b'\) is zero. Any feasible transversal triple of another type has negative sum of \(p'\), and satisfies \(\sum(b'+\kappa)\le0\), as can be checked by taking one index from each column group in the displayed table (\(3\cdot5\cdot7=105\) triples). There are exactly eight zero-score triples and 63 negative-score triples, and the maximum sum of prices plus charges over the latter triples is zero. The maxima of \(b'+\kappa\) in the three respective lists are \(0,25,0\).

\begin{lemma}\label{lem:negative}
From any matching of feasible transversal triples of deficiency \(d'\) in the intermediate instance, one obtains a table matching whose unused original anchors have charge \(E\le25d'\).
\end{lemma}
\begin{proof}
The perfect fractional equality plan uses the eight patterns of sum \(b'=0\), and covers every item with weight one. Thus the sum of all item prices \(b'\) is zero. Used triples of the eight patterns contribute zero to this price sum. On used triples of negative \(p'\)-sum the total price plus charge is nonpositive. On the \(d'\) unused items of each list, the total price plus charge is at most \((0+25+0)d'\) by the column maxima. Summing these bounds, and subtracting the zero total price of the complete inventory, shows that the total charge of items outside the used intended patterns is at most \(25d'\). The backward tracing proof of Lemma~\ref{lem:trace} uses only the intended patterns and their numerical inequalities, so it applies to these triples and gives \(E\le25d'\).
\end{proof}

\paragraph{A linear-size full-triple catalogue.}
Lemma~\ref{lem:distinct} needs a catalogue of full triples of \emph{physical items}, not merely a list of possible numerical values. Listing every permutation of identical copies would inflate the instance. We explain how to generate only \(O(K')\) full triples while supporting the integral plans for all satisfying assignments and the unconditional fractional plan.

Index the \(h\) copies in each position's batch and keep the same index along a control turn. Fix the physical pairings within each variable for each of its two choices (including both types of credits, durations, sorted tree assignments and node keys). At a clause position and a fixed copy index only the three signs of that clause compete for two small and one large physical resource. List every legal local choice from these three resources for each of their candidate uses. There are constantly many choices, and in the doubled plan the same six physical copies of the resources support the three short plus three long first items as explained earlier. Projecting each copy to its original item gives only triples already in these local choices.

For using the slack pieces, partition candidate step occurrences into groups as follows. In each group every piece has the same value and the number of active steps is fixed independently of the plan.
\begin{itemize}
\item For each variable and copy index, each gap \(g_j\) has two candidate steps (one in each true-sign turn); exactly one is active.
\item For every elementary interval of its common refinement, a variable has exactly two candidate steps, one in each choice. Exactly one is active.
\item For a clause position and copy index, a nonincident variable skips the position in either of its true-sign turns, giving two candidate steps, exactly one active. At the three incident variables there are three possible skips by their nonincident signs and three possible short items using small resources. Exactly two of these six steps are active in total, because \((3-t)+(t-1)=2\) for a satisfied clause with \(t\) true literals. In the doubled plan exactly four out of the twelve corresponding occurrences are active, by the same count from the doubled inventory.
\end{itemize}
All candidate step groups have bounded cardinality. A group of \(s\) candidate steps with \(a\) active uses \(a\) positive tokens and \(s-a\) zero tokens, reserved solely for this group. List all token choices from these stocks for the active steps and the inactive loops. For the fractional plan the same choices applied to the doubled stocks and projected to the original items give valid fractional usages. The stocks together contain exactly \(P_0\) tokens because every candidate step belongs to one group and contributes a state. This merely specifies physical copies of the tokens already constructed. For each chain's final triple list the fixed original pairs or the constantly many local clause-resource choices described above. Exact triples with no chain are handled in the same way. All these equality triples belong to the eight intended patterns, hence are full in the intermediate encoding.

It follows that the catalogue has \(O(B+P_0)=O(K')\) triples, generated by bounded local choices per candidate step or original use. It supports the required integral perfect matchings and the unconditional fractional perfect matching. No global truth assignment is enumerated. Splitting a tree or skipped-node piece in the common refinement changes only its chain's number of steps and the corresponding groups; the bound~\eqref{eq:sizeP} already includes all of them.

\paragraph{Conclusion of the distinct-size hardness proof.}
Apply Lemma~\ref{lem:distinct} to this catalogue. It gives \(n'=O(K')=O(N^{a_0+1})\) distinct items with total volume and both LP values \(n'/3\). A satisfying assignment yields a packing in \(n'/3\) bins. A packing in \(n'/3+c\) bins gives a transversal matching of deficiency \(d'\le70c\); Lemma~\ref{lem:negative} yields a table matching with \(E\le25d'\le1750c\). If the formula is not satisfiable, Lemma~\ref{lem:soundness} gives \(E>h/(3+\tau)\), hence
\[
 c>\frac{h}{(3+\tau)1750}
 \ge\left(\frac{2\sqrt{a_0/(a_0+1)}}{(3+\tau)1750}-o(1)\right)\F(n').
\]
Fixing \(\tau\) sufficiently small and \(a_0\) sufficiently large gives every constant \(\gamma<2/(3\cdot1750)=1/2625\). An integer decision threshold is \(n'/3+\lfloor h/((3+\tau)1750)\rfloor\). The transformation has polynomial running time and all output sizes meet the restrictions in Theorem~\ref{thm:hard}. Renaming the final item count \(n'\) as \(n\) proves the stated distinct-size hardness result.

\paragraph{Summary of the reduction algorithm.}
The following list collects the construction steps. Its input is a 3-SAT formula and fixed constants \(\tau,a_0\) selected as a function of the desired hardness coefficient. No step requires a satisfying assignment.
\begin{enumerate}[label=\arabic*.]
\item Normalize the formula and choose \(h\) by the integer bound \(S_h\le N^{a_0}\). Generate the two ordered numerical trees and the clause/node positions of Section~\ref{sec:reduction}.
\item Generate the three physical item lists, assign their type, label and signed numerical score, and construct the two local truth-choice templates at each variable. These templates are used both in computing the inventory and in the feasibility proof.
\item Decompose the control, clause and tree slacks; compute the common refinement at each variable. Generate the catalogue of candidate chains and the fixed token stocks as in Section~\ref{sec:catalogue}. Add the paired states and zero tokens.
\item For the result allowing repeated sizes, apply Table~\ref{tab:code}'s bin-size encoding. For the distinct-size result, use the transversal scores, generate the linear-size catalogue of physical equality triples, and apply Lemma~\ref{lem:distinct}.
\item Output the explicitly listed rational sizes. The reduction also computes the integer thresholds in the preceding hardness proofs. Completeness, the unconditional fractional plan, and Lemmas~\ref{lem:soundness}, \ref{lem:charge} and \ref{lem:negative} prove the promise separation.
\end{enumerate}

\section{Conclusion}\label{sec:conclusion}
Both lower bounds hold at exact volume and with item sizes arbitrarily close to \(1/3\). In the gap construction, common duration items and a separate list of auxiliary pairs reduce the number of missing legal triples lost per extra bin, and the depth-dependent expansion factors improve the second-order term. In the hardness reduction, the joint duration stock and the two limited supplies at each variable enforce opposite literal choices even under a small matching deficiency. The common refinement of two slack lists is what makes the exact-volume transformation independent of these choices.

The remaining asymptotic gap includes the denominator \(\sqrt{\log\log n}\). An important question is whether one can achieve a gap or hardness on the scale \(\sqrt{\log n}\), or prove stronger upper bounds for the exact-volume class. A further question is whether the distinction between repeated and distinct sizes in the hardness coefficient is necessary. The current proof of that restriction uses a general distinct-size transformation, and does not establish optimality of either coefficient.

\begin{samepage}
\paragraph{Funding.}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) -- Project number 453769249, \emph{Fine-grained complexity and algorithms for scheduling and packing}.

\paragraph{AI Use.}
We obtained the results in this paper using ChatGPT Astra 6.3. Several versions were also examined using Claude and Gemini.  
\end{samepage}

\bibliographystyle{plain}

\begin{thebibliography}{99}
\small\setlength{\itemsep}{2pt}\raggedright
\bibitem{caprara} A. Caprara, M. Dell'Amico, J. C. D\'iaz D\'iaz, M. Iori and R. Rizzi.
Friendly bin packing instances without integer round-up property.
\emph{Mathematical Programming} 150(1), 5--17, 2015.
\href{https://doi.org/10.1007/s10107-014-0791-z}{DOI:10.1007/s10107-014-0791-z}.

\bibitem{da} I. Doron-Arad. Additive \(\Omega(\log^*\OPT)\) gap for bin packing with three items per bin. \href{https://arxiv.org/abs/2611.09447}{arXiv:2611.09447}, 2026.

\bibitem{ehps} F. Eisenbrand, N. H\"ahnle, D. P\'alv\H{o}lgyi and G. Shmonin.
Testing additive integrality gaps.
In \emph{SODA}, 1227--1234, 2010.
\href{https://doi.org/10.1137/1.9781611973075.98}{DOI:10.1137/1.9781611973075.98}.

\bibitem{epr} F. Eisenbrand, D. P\'alv\H{o}lgyi and T. Rothvo\ss.
Bin packing via discrepancy of permutations.
In \emph{SODA}, 2011.
\href{https://doi.org/10.1137/1.9781611973082.38}{DOI:10.1137/1.9781611973082.38};
\href{https://arxiv.org/abs/1007.2170}{arXiv:1007.2170}.

\bibitem{es} F. Eisenbrand and G. Shmonin.
Carath\'eodory bounds for integer cones.
\emph{Operations Research Letters} 34(5), 564--568, 2006.
\href{https://doi.org/10.1016/j.orl.2005.09.008}{DOI:10.1016/j.orl.2005.09.008}.

\bibitem{fl} W. Fernandez de la Vega and G. S. Lueker.
Bin packing can be solved within \(1+\varepsilon\) in linear time.
\emph{Combinatorica} 1(4), 349--355, 1981.
\href{https://doi.org/10.1007/BF02579456}{DOI:10.1007/BF02579456}.

\bibitem{gj} M. R. Garey and D. S. Johnson.
\emph{Computers and Intractability: A Guide to the Theory of NP-Completeness}.
W. H. Freeman, 1979.

\bibitem{gg} P. C. Gilmore and R. E. Gomory.
A linear programming approach to the cutting-stock problem.
\emph{Operations Research} 9(6), 849--859, 1961.
\href{https://doi.org/10.1287/opre.9.6.849}{DOI:10.1287/opre.9.6.849}.

\bibitem{gr} M. X. Goemans and T. Rothvo\ss.
Polynomiality for bin packing with a constant number of item types.
\emph{Journal of the ACM}, 2020.
\href{https://doi.org/10.1145/3421750}{DOI:10.1145/3421750}.

\bibitem{hr} R. Hoberg and T. Rothvo\ss.
A logarithmic additive integrality gap for bin packing.
In \emph{SODA}, 2616--2625, 2017.
\href{https://doi.org/10.1137/1.9781611974782.172}{DOI:10.1137/1.9781611974782.172}.

\bibitem{jk} K. Jansen and K.-M. Klein.
About the structure of the integer cone and its application to bin packing.
In \emph{SODA}, 1571--1581, 2017.
\href{https://doi.org/10.1137/1.9781611974782.103}{DOI:10.1137/1.9781611974782.103}.

\bibitem{jkms} K. Jansen, S. Kratsch, D. Marx and I. Schlotter.
Bin packing with fixed number of bins revisited.
\emph{Journal of Computer and System Sciences}, 2013.
\href{https://doi.org/10.1016/j.jcss.2012.04.004}{DOI:10.1016/j.jcss.2012.04.004}.

\bibitem{jm} K. Jansen and M. Mastrolilli.
Scheduling unrelated parallel machines: linear programming strikes back.
Technical report, Kiel University, 2010.
\url{https://d-nb.info/1020285699/34}.

\bibitem{jop} K. Jansen, F. Ohnesorge and L. Pirotton.
Linear configuration support for additive-one bin packing.
\href{https://arxiv.org/abs/2612.07749}{arXiv:2612.07749}, 2026.

\bibitem{jpt} K. Jansen, L. Pirotton and M. Tutas.
The support of bin packing is exponential.
In \emph{ESA}, LIPIcs 351, 48:1--48:16, 2025.
\href{https://doi.org/10.4230/LIPIcs.ESA.2025.48}{DOI:10.4230/LIPIcs.ESA.2025.48}.

\bibitem{jso} K. Jansen and R. Solis-Oba.
A polynomial time OPT + 1 algorithm for the cutting stock problem with a constant number of object lengths.
\emph{Mathematics of Operations Research} 36(4), 743--753, 2011.
\href{https://doi.org/10.1287/moor.1110.0515}{DOI:10.1287/moor.1110.0515}.

\bibitem{jsoc} K. Jansen and R. Solis-Oba.
A simple OPT + 1 algorithm for cutting stock under the modified integer round-up property assumption.
\emph{Information Processing Letters} 111(10), 479--482, 2011.
\href{https://doi.org/10.1016/j.ipl.2011.02.009}{DOI:10.1016/j.ipl.2011.02.009}.

\bibitem{kk} N. Karmarkar and R. M. Karp.
An efficient approximation scheme for the one-dimensional bin-packing problem.
In \emph{FOCS}, 312--320, 1982.
\href{https://doi.org/10.1109/SFCS.1982.61}{DOI:10.1109/SFCS.1982.61}.

\bibitem{marcotte} O. Marcotte.
An instance of the cutting stock problem for which the rounding property does not hold.
\emph{Operations Research Letters} 4(5), 239--243, 1986.
\href{https://doi.org/10.1016/0167-6377(86)90009-X}{DOI:10.1016/0167-6377(86)90009-X}.

\bibitem{oa} OpenAI. Additive hardness and unbounded configuration gaps in bin packing. Public preprint, September 24, 2026. \href{https://github.com/openai/math/tree/main/preprints/Additive-hardness-and-unbounded-configuration-gaps-in-bin-packing-September-24-2026}{OpenAI math repository (GitHub)}.

\bibitem{rip} A. Ripatti. Slot trees and the additive configuration gap in bin packing. \href{https://arxiv.org/abs/2612.24601}{arXiv:2612.24601}, 2026.

\bibitem{roth} T. Rothvo\ss.
Better bin packing approximations via discrepancy theory.
\emph{SIAM Journal on Computing} 45(3), 930--946, 2016.
\href{https://doi.org/10.1137/140955367}{DOI:10.1137/140955367}.

\bibitem{st95} G. Scheithauer and J. Terno.
The modified integer round-up property of the one-dimensional cutting stock problem.
\emph{European Journal of Operational Research} 84(3), 562--571, 1995.
\url{https://www.sciencedirect.com/science/article/pii/037722179500022I}.

\bibitem{st97} G. Scheithauer and J. Terno.
Theoretical investigations on the modified integer round-up property for the one-dimensional cutting stock problem.
\emph{Operations Research Letters} 20(2), 93--100, 1997.
\url{https://www.sciencedirect.com/science/article/pii/S0167637796000478}.

\bibitem{sebo} A. Seb\H{o} and G. Shmonin.
Proof of the modified integer round-up conjecture for bin packing in dimension 7.
Personal communication, 2009, as cited in~\cite{epr}.
See also the \href{https://www-id.imag.fr/astec09/ncst/Shmonin.pdf}{ASTEC 2009 presentation}.

\bibitem{song} Z. Song.
Iterated-logarithmic additive hardness for bin packing.
Cryptology ePrint Archive, Report 2026/2644, 2026. \url{https://eprint.iacr.org/2026/2644}; \href{https://opencryptology.org/2026/2644}{public bibliographic record}.

\bibitem{ws} D. P. Williamson and D. B. Shmoys.
\emph{The Design of Approximation Algorithms}.
Cambridge University Press, 2011, Chapter 17, Problem 3.

\bibitem{ys} R. Yuan and Z. Sun. Additive rounding in exact-volume bin packing. Hexagon preprint repository, identifier 2610.00395v3, December 14, 2026. \url{https://hexagonmath.org/pdf/2610.00395v3}.
\end{thebibliography}

\end{document}